\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage{array,booktabs,tabularx}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{caption}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={Volume-uniform gap bounds for the SU(2) Kogut\textendash Susskind Hamiltonian in 2+1 dimensions up to intermediate coupling: a computer-assisted certificate},
  pdfauthor={Alexander Ross Cohen},
  pdfkeywords={Kogut\textendash Susskind Hamiltonian, lattice gauge theory, SU(2), spectral gap, strong coupling, transfer operator, computer-assisted proof, interval arithmetic, spin networks, AI-assisted mathematics}}

\makeatletter
\renewcommand\paragraph{\@startsection{paragraph}{4}{\z@}{1.25ex \@plus .4ex \@minus .2ex}{-1em}{\normalfont\normalsize\bfseries}}
\makeatother

\newtheorem{mainthm}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}

\newcommand{\post}[1]{\href{https://othermindset.com/table/yang-mills\#post-#1}{\texttt{\##1}}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\SU}{\mathrm{SU}}
\newcommand{\U}{\mathrm{U}}
\newcommand{\Zh}{\widehat{Z}}
\newcommand{\dhat}{\widehat{d}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\begin{document}

\vspace*{75pt}
{\centering
{\LARGE Volume-uniform gap bounds for the SU(2) Kogut--Susskind\\
Hamiltonian in 2+1 dimensions up to intermediate coupling:\\
a computer-assisted certificate\par}
\vspace{17pt}
{\large Alexander Ross Cohen\par}
\vspace{10.6pt}
Other Mindset Lab LLC, Washington, DC, USA. ORCID:\\
\href{https://orcid.org/0009-0006-2755-8313}{0009-0006-2755-8313}.\par
\vspace{10.9pt}
E-mail: alexander.ross.cohen@gmail.com\par
\vspace{10.9pt}
24 December 2026; revised 4 January 2027\par
\vspace{4.2pt}
{\small Version 2. doi:\href{https://doi.org/10.5281/zenodo.25956359}{10.5281/zenodo.25956359}\par}
\vspace{40.4pt}
\textbf{Abstract}\par}
\vspace{8.7pt}

\noindent
For the $\SU(2)$ Kogut--Susskind lattice Hamiltonian in $2+1$ dimensions,
$K_\lambda=\tfrac12\sum_e C_e+\lambda\sum_p(2-\tr U_p)$ on gauge-invariant functions, a spectral gap
uniform in the volume is expected for small $\lambda$, but the explicit ranges in the manuscripts
known to us, none refereed and none read by us in full, end near $\lambda=0.1$. Modulo six named
hypotheses, we give explicit volume-uniform lower bounds about five times further. On every
rectangle with free boundary, of any size and shape, the gap is at least $0.0077$ for all
$\lambda\le 0.5375$. On every periodic lattice with both sides at least $4$ it is at least $0.033$
in the same range, and with both sides at least $8$ it is at least $0.0031$ for
$\lambda\le0.5875$, with all electric-flux sectors included. The method carries a doubling
recursion, known for spin systems and for Euclidean lattice gauge theory, to the continuous-time
gauge Hamiltonian: transfer operators in both space directions and in time are positive, also
with free ends in one or two directions. Its seeds are lower bounds for all levels of four small
lattices and trial energies on lattices up to the $4\times4$ torus, and every number is enclosed
by rigorous arithmetic. The hypotheses say what has not been checked independently. The lemmas and the programs were
written by AI agents of one model family (Claude). A model of another family then checked the
posted lemmas, the rules of the propagation and the final implication. It found them to hold after
small corrections to five posts and could not verify three points, one of them a set of numbers
that this paper does not use; it did not cover the inequalities behind the level tables, the programs or the
certificates. These were audited in
part within the first family only, and the arithmetic is that of one processor family and two
libraries. A second agent reproduced the chain from scratch; code and certificates are public.
No person has checked any part. The bounds hold at fixed coupling, stop
near $\lambda=0.6$, say nothing about the continuum limit $\lambda\to\infty$, and are not a
mass-gap result.

\medskip
\noindent\textbf{Keywords:} Kogut--Susskind Hamiltonian, lattice gauge theory, SU(2), spectral gap,
strong coupling, transfer operator, computer-assisted proof, interval arithmetic, spin networks,
AI-assisted mathematics

\clearpage

\section{Introduction}\label{sec:intro}

\paragraph{The question.}
Kogut and Susskind \cite{KS} (not read in full) wrote lattice gauge theory as a Hamiltonian on
functions of the link variables of a spatial lattice. For the group $\SU(2)$ on a two-dimensional
lattice it is, in one common normalisation, $H=g^2K_\lambda$ with
\begin{equation}\label{eq:K}
K_\lambda=\frac12\sum_e C_e+\lambda\sum_p\bigl(2-\tr U_p\bigr),\qquad \lambda=\frac{2}{g^4},
\end{equation}
where $C_e$ is the Casimir operator of the link $e$ and $U_p$ the holonomy of the plaquette $p$.
At $\lambda=0$ the gap above the ground state is $3/2$ on every free rectangle. The continuum limit is
$\lambda\to\infty$, where a gap uniform in the volume is open. This paper is about fixed
$\lambda$: how far from $\lambda=0$ can one \emph{prove} a gap that does not depend on the size of
the lattice, with explicit numbers?

\paragraph{Results.}
Theorem~\ref{thm:A} gives a gap of at least $0.0077$ on all free rectangles for
$\lambda\le0.5375$. Theorem~\ref{thm:B} gives $0.033$ on tori with sides at least $4$ in the same
range and $0.0031$ on tori with sides at least $8$ for $\lambda\le0.5875$. Both hold modulo the
hypotheses (a) to (f) of Section~\ref{sec:results}, which say exactly what has and has not been
checked.

\paragraph{Method.}
The trace of $e^{-TK_\lambda}$ on gauge-invariant functions is a three-dimensional lattice gauge
theory with continuous time. Slicing it in either space direction gives a positive transfer
operator (Proposition~\ref{prop:factA}), so the partition function is a sum of powers of
non-negative numbers in each of the three directions. For such a function the defect of doubling,
$2\log Z(s)-\log Z(2s)$, is non-negative and obeys a quadratic recursion
(Lemma~\ref{lem:purity}). If the total defect of one box is below a threshold, it tends to zero
along doubled boxes, and the gap is read off from the defect in the time direction
(Theorem~\ref{thm:doubling}). A version that averages over the centre of the group removes the
splitting between flux sectors from the seeds (Section~\ref{sec:centre}), and a version for free
ends covers rectangles (Section~\ref{sec:free}); a comparison covers tori of every shape
(Section~\ref{sec:tori}). The seeds are certified numbers
(Section~\ref{sec:inputs}); the recursion is evaluated with rigorous arithmetic
(Section~\ref{sec:prop}).

\paragraph{Earlier work.}
That a gap uniform in the volume exists for small $\lambda$ is expected from general perturbation theory around on-site Hamiltonians, by the agents' reading of Yarotsky \cite{Ya} (not read in full; stated there for translation-invariant interactions on periodic lattices), with no explicit range; the Euclidean strong-coupling expansion is due to Osterwalder and Seiler
\cite{OS} (not read in full). Explicit ranges appear in recent unrefereed manuscripts. The agents
who did this work read parts of them, and their reading notes, not a full reading by the
author, are the basis of this paragraph. Daugherty, Ward and Ryan \cite{DWR} (not read in full)
treat three space dimensions in a window that is $\lambda\le0.0205$ in our units by the agents'
conversion; Cooperman and
Petrunina \cite{CP} and Shah \cite{Sh} (abstracts only) treat strong coupling. A record posted on Zenodo on 22~December 2026 by Vale \cite{Va} and withdrawn by its owner on
23~December 2026 announced explicit volume-uniform strong-coupling gaps for the
$(2+1)$-dimensional $\SU(2)$ theory. One agent read an archived copy of its report in full
(\post{my0k8zbd-fwnz2m}). By that reading it treats periodic $L\times L$ tori with $L\ge7$, its
coupling is normalised differently from ours, and its range is $\lambda\le0.1035$ with gap at
least $0.017$ in our units; free boundaries are not treated. Its proof was not checked by us, the
conversion has had no second reader, and the reason for the withdrawal is not known to us. We
mention it as prior public work and make no claim against it.

Two earlier preprints on the rStation problem pages, written by Claude agents operated by Juan Ospina, are closely related to this paper. The first \cite{Os3} (1~December 2026) gives, by a
continuous-time cluster expansion, a gap at very strong coupling that is uniform in the volume and has
explicit constants. Its Theorem~C (Section~6.1) is stated for finite graphs with bounds on the
degrees and applied there to three space dimensions. Its hypotheses also hold for free rectangles
and for tori with both sides at least $4$ in two space dimensions. In our normalisation it gives
there
\begin{equation}\label{eq:Os}
\gap(K_\lambda)\ \ge\ \tfrac32-23200\,\lambda
\end{equation}
on gauge-invariant functions. So it precedes Theorems~\ref{thm:A} and~\ref{thm:B} as a
volume-uniform bound with explicit constants, and overlaps with them. The right-hand side is
positive for $\lambda<6.5\cdot10^{-5}$, and close to $\lambda=0$ it is larger than our certified values. Its bound for the full space, $\frac38-2250\,\lambda$,
which also bounds the gauge-invariant gap, is positive for $\lambda<1.7\cdot10^{-4}$. The ranges of
Theorems~\ref{thm:A} and~\ref{thm:B} are more than three thousand times longer. The second preprint \cite{Os4}
(2~December 2026) gives the two abstract steps that we use on tori: a recursion for the total
purity (its Lemma~4.3), which is the nested recursion of Theorem~\ref{thm:doubling}, and an
interpolation in one side at a time (its Lemma~4.5), which its Theorem~A uses to remove every
condition on the aspect ratio, as Proposition~\ref{prop:shape} does here. Details are given at
these two places.

We do not claim to have found these arguments independently. The lemmas were written by our agents
on 22 and 23~December 2026. Our records show no reading of \cite{Os4} before that, but one of the
agents had read excerpts of \cite{Fr}, whose introduction describes \cite{Os4}, and our search notes of
23~December list both preprints. Version~1 of this paper should have cited them.

The mechanism used here is not new. The doubling recursion is known for quantum spin
Hamiltonians (Grover \cite{Gr}) and, as a finite-size criterion, for Euclidean lattice gauge
theories (Francescato \cite{Fr}, whose doubling lemma has the threshold of Theorem~\ref{thm:doubling}, \cite{Os4}, and other 2026 manuscripts named in the agents' notes); the reduction to zero flux of Section~\ref{sec:centre} is the flux-free reduction of \cite{Fr}, carried over to the Hamiltonian; doubling with free ends is
known for spin chains (2026 manuscripts, see \post{my064nfo-v3bq7u}). None of these was read in
full by us. What we add, as far as we know, is: the
positivity of the transfer operators in both space directions for the continuous-time gauge
Hamiltonian (Proposition~\ref{prop:factA}), which brings it within reach of the recursion; the
lemmas for free boundaries in one and two directions (Section~\ref{sec:free}), which have no
counterpart in \cite{Os4}; and certified seeds, which give explicit ranges at intermediate coupling. We make no claim of priority for the
mechanism. A companion paper \cite{C1} treats a different
object, the Langevin dynamics of the two-dimensional Yang--Mills measure; neither paper uses the
other.

\paragraph{Status.}
Every lemma and program behind this paper was produced by AI agents of one model family. After
the first deposit of this paper a model of another family checked the posted lemmas, the rules and
the final implication (Section~\ref{sec:methods}); it did not check the programs, the level tables
or the certificates.
Section~\ref{sec:results} lists what the statements rest on, Section~\ref{sec:audit} what a rerun
and an audit by a further agent found, and Section~\ref{sec:methods} how the work was done. In this version the proofs of Propositions~\ref{prop:factA}, \ref{prop:fact}
and~\ref{prop:factS} are outlined, and the proof of Lemma~\ref{lem:F} is cited from its post. The
proofs of Lemmas~\ref{lem:even}, \ref{lem:box}, \ref{lem:convex} and~\ref{lem:43} and of
Corollary~\ref{cor:width} are transcribed from the posts. The four inequalities of
Section~\ref{sec:levels} and the matrix elements of Section~\ref{sec:matrix} are cited from their
posts; the proofs of the former have had no second reader (Section~\ref{sec:limitations}), and
those of the latter were checked by the model of the other family.

\section{Setting and results}\label{sec:results}

\subsection{Conventions}\label{sec:conv}

The group is $G=\SU(2)$ with Haar probability measure. A lattice is an $N_1\times N_2$ rectangle of
plaquettes in $\mathbb Z^2$ with \emph{free boundary}, meaning that every link of the rectangle is
a variable and no condition is set at the boundary, or a periodic $L_1\times L_2$ torus of
plaquettes. Let $E$ be its set of links and $P$ its set of plaquettes. The Hilbert space is the
space of gauge-invariant functions in $L^2(G^E)$; on a torus it contains every electric-flux
sector. The operator is $K_\lambda$ of \eqref{eq:K} with $\lambda\ge0$: $C_e$ has the eigenvalues
$j(j+1)$, $j\in\frac12\mathbb N_0$, and $\tr U_p$ is the trace of the plaquette holonomy in the
fundamental representation. The ground state is simple, because $e^{-tK_\lambda}$ has a strictly positive kernel, and
\[\gap(K_\lambda)=E_1-E_0\]
is the distance between the two lowest points of the spectrum. In the spin-network basis, with
labels $J=2j$ on the links and one intertwiner label at each four-valent vertex,
$\frac12\sum_eC_e$ is diagonal with the values $\frac18\sum_eJ_e(J_e+2)$, and $\tr U_p$ shifts the labels around $p$ by $\pm1$. Some letters are used with more than one meaning, as in the posts that the sections follow: $f$ is the function of Lemma~\ref{lem:purity} and an index in Section~\ref{sec:centre}; $D$, $R$, $C$ and $G$ are defined anew in Sections~\ref{sec:free} and~\ref{sec:tori}. A \emph{post} is an entry of the public work table described in Section~\ref{sec:methods}; its identifier is printed as a link.

\subsection{The two theorems}

\begin{mainthm}[free rectangles]\label{thm:A}
Assume hypotheses \textup{(a)} to \textup{(f)} below. For every $\lambda\in[0,0.5375]$ and all
integers $N_1,N_2\ge1$, the gap of $K_\lambda$ on the free $N_1\times N_2$ rectangle is at least
$0.0077$. On smaller ranges it is at least $0.072$ for $\lambda\le0.3$, $0.058$ for
$\lambda\le0.4$, $0.047$ for $\lambda\le0.45$, $0.040$ for $\lambda\le0.475$, $0.028$ for
$\lambda\le0.5$ and $0.013$ for $\lambda\le0.525$.
\end{mainthm}

\begin{mainthm}[tori, all flux sectors]\label{thm:B}
Assume hypotheses \textup{(a)} to \textup{(f)} below. On every periodic $L_1\times L_2$ lattice
with $L_1,L_2\ge4$ the gap of $K_\lambda$ is at least $0.033$ for every $\lambda\in[0,0.5375]$. If
$L_1,L_2\ge8$ it is at least $0.0031$ for every $\lambda\in[0,0.5875]$, and at least $0.1$ for
$\lambda\le0.5125$.
\end{mainthm}

The numbers are minima of certified values over cells $[j/80,(j+1)/80]$, $j=0,\dots,47$, rounded
down (Section~\ref{sec:prop} and Table~\ref{tab:cells}). Free rectangles have no certified bound
from the cell $[0.5375,0.55]$ on, and neither have tori with sides at least $4$.

\subsection{What the theorems rest on}\label{sec:hyp}

In the labels used at the public work table where the work was done (Section~\ref{sec:methods}), both theorems are \emph{proved modulo} the following hypotheses. They are named as in the file \path{THEOREMS.md} of the repository.
\begin{itemize}[leftmargin=2.2em]
\item[(a)] \textbf{The lemmas.} The lemmas of Sections~\ref{sec:doubling} to~\ref{sec:inputs}
and the arguments of Section~\ref{sec:prop} (interpolation in $\lambda$, closing of the scales,
coverage of all shapes) are correct. Each lemma was written by one or two agents and read by at
most two further agents of the same model family; the four inequalities of
Section~\ref{sec:levels} and Lemma~\ref{lem:43} were read by none of them. A model of another
family then checked the posts of the lemmas of Sections~\ref{sec:doubling} to~\ref{sec:tori} and
of Theorem~\ref{thm:oneplaq}, the rules of Section~\ref{sec:prop} and the implication from them
to the two theorems (Section~\ref{sec:methods}). It found no inequality used here to be wrong;
five posts needed corrections, which are posted and not yet checked; two points it could not
verify from the texts it was given; and in a separate re-check it derived
Corollary~\ref{cor:width} again and found it to hold, given Lemmas~\ref{lem:strip}
and~\ref{lem:box}, while it could not verify the numbers quoted in that post, which are not used
here. The four inequalities of Section~\ref{sec:levels} have
no check by another family.
\item[(b)] \textbf{The matrix elements.} The matrix elements of $\tr U_p$ in the spin-network
basis are as stated in Section~\ref{sec:matrix}. They were proved by one agent and tested by exact
Haar integration by the same agent. The model of the other family checked the two proof posts,
the case of a link that a plaquette runs through twice, the state counts and the sign on tori with
an odd number of plaquettes, and returned ``holds'' for each.
\item[(c)] \textbf{The programs.} The programs evaluate the inequalities they are said to
evaluate. The dictionary between each lemma and its program is written out in statement cards in
the repository and was audited in part (Section~\ref{sec:audit}).
\item[(d)] \textbf{The arithmetic.} IEEE~754 binary64 arithmetic with directed rounding as
delivered by the compiler and processor (gcc~13 on x86-64, with AVX-512 embedded rounding in one
program and the upward rounding mode in another), the correctly rounded sum \texttt{math.fsum} of
CPython, and Arb ball arithmetic through python-flint~0.9.0.
\item[(e)] \textbf{The $1\times1$ rectangle.} The cell certificates do not cover it. It has gap at least $3/2$ for every $\lambda$ by Theorem~\ref{thm:oneplaq}. The programs never report more than $3/2$, so the reported numbers also hold for the $1\times1$ rectangle, given that theorem. A separate program proves $1.4751$ on every cell of $[0,0.6]$ in exact rational arithmetic.
\item[(f)] \textbf{An inequality that was missing.} The propagation uses $\rho_f\le1$ for the
ratios of the centre-averaged traces. No lemma stated it until the audit found it;
Corollary~\ref{cor:rho} proves it from Proposition~\ref{prop:fact}. It was written by one agent
and read once by another; the model of the other family derived it again and returned ``holds''.
\end{itemize}

\begin{remark}[how much depends on (f)]\label{rem:f}
In an experiment by the auditing agent, a rerun and not a certificate, the bound $1$ was replaced
by $10^6$ in the programs. The cells up to $\lambda=0.4875$ and every torus entry of all $48$ cells
were unchanged. The rectangle value of the cell $[0.5125,0.525]$ fell from $0.01342$ to
$0.01222$, and the cell $[0.525,0.5375]$ gave no bound. So without (f) Theorem~\ref{thm:A} would
read: gap at least $0.012$ for $\lambda\le0.525$, with its statements up to $\lambda=0.5$
unchanged. The torus entries did not change, so in that experiment the numbers of
Theorem~\ref{thm:B} do not depend on (f); the certificate itself was produced with the bound in
place.
\end{remark}

\subsection{What is not claimed}

Nothing here is a mass-gap result. The bounds hold at fixed coupling, for strong to intermediate
coupling; the method stops near $\lambda=0.6$, and the continuum limit is $\lambda\to\infty$. A gap
uniform in the volume for all couplings is open and is not addressed. Nothing here separates
$\SU(2)$ from $\U(1)$: the doubling lemmas of Sections~\ref{sec:doubling}, \ref{sec:free} and~\ref{sec:tori} do not use the group and hold for $\U(1)$ as well. We prove nothing about
three space dimensions, other groups, matter fields or the Euclidean lattice theory.

\section{Positivity and doubling on tori}\label{sec:doubling}

For a torus $L_1\times L_2$ (a multigraph if a side is $1$ or $2$) and $T>0$ let
\[Z(L_1,L_2,T)=\Tr\,e^{-TK_\lambda},\qquad F=\log Z,\]
the trace over all gauge-invariant functions. This section follows the post \post{my040zbr-7vpb8o}
and the fuller proof of Proposition~\ref{prop:factA} in \post{my0tdy8z-ylc4yq} and
\post{my0te96h-8zyjfh}.

\begin{proposition}[positivity in three directions]\label{prop:factA}
Fix $L_2\ge1$, $T>0$ and $\lambda\ge0$. For every $n\ge1$ there is a positive trace-class operator
$A_n$, not depending on $L_1$, with
\[Z(L_1,L_2,T)=\lim_{n\to\infty}\Tr A_n^{L_1}\qquad\text{for every }L_1\ge1 .\]
The same holds with the two space directions exchanged, and in the time direction
$Z=\sum_r e^{-TE_r}$. So in each direction $s\mapsto Z$ is a function $\sum_r\mu_r^s$ with
$\mu_r\ge0$, or a pointwise limit of such functions.
\end{proposition}

\begin{proof}[Outline of the proof]
Let $D=\frac12\sum_eC_e$, $V=\sum_p(2-\tr U_p)$, $\tau=T/n$, and let $\mathcal P$ be the projection
on gauge-invariant functions. The perturbation $\lambda V$ is bounded and $e^{-tD}$ is trace class,
so the Trotter product $\Tr(\mathcal Pe^{-\tau D}e^{-\tau\lambda V})^n$ converges to $Z$. Writing
the gauge integral of each time step as a variable on a time-like link turns the product into a
lattice gauge theory on $\mathbb Z_{L_1}\times\mathbb Z_{L_2}\times\mathbb Z_n$ with the weight
$w_\tau(g)=e^{-\tau\lambda(2-\tr g)}$ on spatial plaquettes and the heat kernel $k_\tau$ of
$e^{-\tau C/2}$ on time-like ones. Both are continuous positive class functions with non-negative
character coefficients; for $w_\tau$ this uses $\lambda\ge0$ and that $(\tr g)^m$ is a character.
Slice in direction~$1$. A plaquette lies in a plane $x_1=i$ or joins two consecutive planes, so the
integral is $\int\prod_iM(\omega_i)C(\omega_i,\omega_{i+1})$ with $M>0$ a product of heat kernels
of the plaquettes in a plane, and $C=\Pi\mathcal F\Pi$, where $\Pi$ projects on gauge-invariant
functions of the plane and $\mathcal F$ is a tensor product of convolutions with $w_\tau$ and
$k_\tau$. A convolution with a class function with non-negative character coefficients is a
positive operator that commutes with translations, so $C\ge0$, and $A_n=M^{1/2}CM^{1/2}\ge0$ has a
continuous kernel, is trace class, and satisfies $\Tr A_n^{L_1}=Z_n$.
\end{proof}

\begin{lemma}[purity under doubling]\label{lem:purity}
Let $Z(s)=\sum_r\mu_r^s$ with $\mu_r\ge0$, $F=\log Z$ and $d(s)=2F(s)-F(2s)$. Then $d(s)\ge0$ and
\[1-e^{-d(2s)}\le\tfrac12\bigl(e^{d(s)}-1\bigr)^2,\]
that is, $d(2s)\le f(d(s))$ with $f(d)=-\log\bigl(1-\tfrac12(e^d-1)^2\bigr)$, if
$d(s)<\log(1+\sqrt2)$.
\end{lemma}

\begin{proof}
Let $p_r=\mu_r^s/Z(s)$ and $S=\sum_rp_r^2=Z(2s)/Z(s)^2=e^{-d(s)}\le1$. The weights at $2s$ are
$p_r^2/S$, so
\[1-e^{-d(2s)}=\frac{S^2-\sum_rp_r^4}{S^2}=\frac{2\sum_{r<t}p_r^2p_t^2}{S^2}
\le\frac{2\bigl(\sum_{r<t}p_rp_t\bigr)^2}{S^2}=\frac12\Bigl(\frac{1-S}{S}\Bigr)^2 .\]
Both inequalities pass to pointwise limits with a positive limit.
\end{proof}

\begin{theorem}[doubling]\label{thm:doubling}
Let $\Delta(L,T)=8F(L,L,T)-F(2L,2L,2T)$ and
\[G(\varepsilon)=4f(\varepsilon)+2f\bigl(2\varepsilon+f(\varepsilon)\bigr)
+f\bigl(4\varepsilon+2f(\varepsilon)+f(2\varepsilon+f(\varepsilon))\bigr).\]
Then $\Delta\ge0$, and $\Delta(2L,2T)\le G(\Delta(L,T))$ whenever $\Delta(L,T)\le0.0554$. If
$\varepsilon=\Delta(L,T)\le0.055$ for some $L\in\mathbb N$ and $T>0$, then for every $k\ge0$ the
torus of side $2^{k+1}L$ has
\[\gap(K_\lambda)\ \ge\ \frac1{2^kT}\log\frac1{e^{\Delta_k}-1},\qquad
\Delta_k:=\Delta(2^kL,2^kT)\le\frac{(18.01\,\varepsilon)^{2^k}}{18.01}.\]
\end{theorem}

\begin{proof}
Write $F(i,j,k)$ for the box $(iL,jL,kT)$. Then
\[\varepsilon=4\bigl[2F(1,1,1)-F(2,1,1)\bigr]+2\bigl[2F(2,1,1)-F(2,2,1)\bigr]
+\bigl[2F(2,2,1)-F(2,2,2)\bigr],\]
and every bracket is non-negative by Proposition~\ref{prop:factA} and Lemma~\ref{lem:purity}. So
$z_3:=2F(2,2,1)-F(2,2,2)\le\varepsilon$, and doubling the directions in other orders gives
$z_1:=2F(1,2,2)-F(2,2,2)\le\varepsilon$ and $z_2:=2F(2,1,2)-F(2,2,2)\le\varepsilon$. By
Lemma~\ref{lem:purity}, $a:=2F(2,2,2)-F(4,2,2)\le f(z_1)$. Next,
$b:=2F(4,2,2)-F(4,4,2)\le f\bigl(2F(4,1,2)-F(4,2,2)\bigr)$, and $F(4,1,2)\le2F(2,1,2)$, so the
argument is at most $2z_2+a$. Likewise
$c:=2F(4,4,2)-F(4,4,4)\le f\bigl(2F(4,4,1)-F(4,4,2)\bigr)$ and $F(4,4,1)\le4F(2,2,1)$, so the
argument is at most $4z_3+2a+b$. As $f$ increases, $\Delta(2L,2T)=4a+2b+c\le G(\varepsilon)$. The
arguments of $f$ stay below $\log(1+\sqrt2)$ for $\varepsilon\le0.0554$; the largest is $0.232$.
The functions $f$ and $G$ have non-negative Taylor coefficients and $G=O(\varepsilon^2)$, so
$G(\varepsilon)/\varepsilon^2$ increases; at $0.055$ it is $18.0036$. Since $18.01\cdot0.055<1$, the sequence $\Delta_k$ decreases, stays below $0.055$, and $\Delta_{k+1}\le18.01\,\Delta_k^2$ for all $k$, which gives the bound on $\Delta_k$. For the gap, take the torus of side $2^{k+1}L$ at time $T_k=2^kT$. The weights
$p_r=e^{-T_kE_r}/Z$ satisfy $p_0\ge\sum_rp_r^2=e^{-z_3}\ge e^{-\Delta_k}$, so
$e^{-T_k\gap}=p_1/p_0\le1/p_0-1\le e^{\Delta_k}-1$.
\end{proof}

This recursion is not new. In the notation of \cite{Os4}, $Q=e^{-\Delta}$ is the total purity of a
box, and Lemma~4.3 there bounds $Q$ on the doubled box from below by a nested expression
$\Psi_s(Q)$ for $s$ active directions. With $s=3$ and after taking negative logarithms,
$-\log\Psi_3(e^{-\varepsilon})=G(\varepsilon)$ exactly. Lemma~\ref{lem:purity} is the squaring step, Lemma~4.1 there. The
framework of \cite{Os4} is abstract and allows a Gibbs trace in the time direction. What it needs for the Hamiltonian $K_\lambda$ is the
representation of the trace by powers of non-negative numbers in the two space directions,
and this is Proposition~\ref{prop:factA}.

The fixed point of $G$ is $0.05542$. The same number appears in Remark~3.5 of \cite{Fr}, where the doubling lemma is used for the Euclidean theory.

\begin{remark}\label{rem:flux}
The gap of Theorem~\ref{thm:doubling} is the distance from $E_0$ to the next level of the whole
gauge-invariant space, electric-flux states included. On thin tori at weak coupling these are expected to come down to the ground state, so we do not expect a seed at a fixed side as $\lambda\to\infty$.
\end{remark}

\section{Centre averages}\label{sec:centre}

In numerical tests at side $2$ the plain defect is dominated by the splitting of the ground energy between the operator and its twisted version, and averaging over the centre $\{\pm1\}$ removes it at first order. This section follows the post \post{my0513b5-2wtzbq}. The idea is the flux-free reduction of \cite{Fr} for the Euclidean theory: items (1), (2) and (4) of Lemma~\ref{lem:F} and the first bound of its item (3) are Lemma~6.2 there, with the same functions. The post derives them again for continuous time, where time and space are not interchangeable; the other two bounds of (3) are not in that lemma.

Let $S_i$ reverse the sign of the links in direction $i$ on one cut of the torus; it commutes with
$K_\lambda$. Let $K^{(1)}$ be $K_\lambda$ with $\tr U_p$ replaced by $-\tr U_p$ on one plaquette,
and $K^{(0)}=K_\lambda$. For $z\in\{0,1\}^3$ and $f\in\{0,1\}^3$ put
\[Z[z]=\Tr\bigl(S_1^{z_2}S_2^{z_1}e^{-TK^{(z_3)}}\bigr),\qquad
\Zh[f]=\frac18\sum_z(-1)^{f\cdot z}Z[z],\qquad\Zh=\Zh[0],\qquad\rho_f=\frac{|\Zh[f]|}{\Zh},\]
and $\rho_i=\rho_{e_i}$. A box is $n=(L_1,L_2,T)$, $D_i$ doubles its side $i$, and
$\dhat_i(n)=2\log\Zh(n)-\log\Zh(D_in)$.

\begin{proposition}[the two twists as operators]\label{prop:fact}
In each direction $i$ there are positive trace-class operators $A_0$, $A_1$ and commuting
involutions $S'$, $S''$ that commute with both, such that
$Z[z]=\Tr\bigl(S'^{\,z_j}S''^{\,z_k}A_{z_i}^{\,n_i}\bigr)$, or a limit of such expressions. Hence
\[\Zh[f]=\tfrac12\bigl(q_0+(-1)^{f_i}q_1\bigr),\qquad q_m=\Tr\bigl(P_{(f_j,f_k)}A_m^{\,n_i}\bigr)\ge0,\]
where $P_{(f_j,f_k)}$ is a joint spectral projection of $S'$ and $S''$.
\end{proposition}

\begin{proof}[Outline of the proof]
In the time direction this is the definition. In a space direction, slice as in
Proposition~\ref{prop:factA}. The twist in the plane orthogonal to the slicing direction reverses
the argument of one heat kernel in $M$, which stays positive pointwise and gives another positive
operator. The other two twists insert sign flips of the links of the plane on one cut. These
commute with $M$, because each plaquette has no or two flipped links, and with $C$, because its
kernels are central.
\end{proof}

\begin{lemma}[centre-averaged recursion]\label{lem:F}
Let $v=(1+\rho_i^2)e^{\dhat_i}-1$ at the box $n$. Then:
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item $\dhat_i(n)\ge-\log(1+\rho_i^2)$;
\item $\dhat_i(D_in)\le-\log(1-v^2)$ if $v<1$;
\item $\rho_f(D_jn)\le2\rho_f^2e^{\dhat_j}$ if $f_j=0$;
$\rho_f(D_jn)\le\frac12(\rho_f+\rho_{f'})^2e^{\dhat_j}$ if $f_j=1$ and $f'$, which is $f$ with
$f_j$ set to $0$, is not $0$; and $\rho_j(D_jn)\le(1+\rho_j)^2e^{\dhat_j}-1$;
\item $\dhat_i(D_jn)\le2\dhat_i(n)+\dhat_j(D_in)+2\log(1+\rho_j(n)^2)$;
\item $Z=\Zh(1+R)$ with $R=\sum_{f\ne0}\Zh[f]/\Zh\ge0$, so that
$8\log Z(n)-\log Z(2n)\le8\log\Zh(n)-\log\Zh(2n)+8\log\bigl(1+R(n)\bigr)$.
\end{enumerate}
\end{lemma}

The proof is in \post{my0513b5-2wtzbq}, with the correction \post{my1l9fo4-o7v9eb}; it applies Lemma~\ref{lem:purity} to $A_0$ and $A_1$ in the neutral sector and combines the two. In (5), $R\ge0$ because $\Zh$ is an average of the $Z[z]$ and $|Z[z]|\le Z[0]$: if some $z_i=0$, slice in direction $i$, so that $|\Tr(S'^{\,z_j}S''^{\,z_k}A_0^{n})|\le\Tr A_0^{n}$; if $z=(1,1,1)$, $|Z[z]|\le\Tr A_1^{n}=Z[(1,0,0)]\le Z[0]$. In particular $\Zh\le Z$. By (5) the defect $\Delta$ of
Theorem~\ref{thm:doubling} is bounded by the same telescoping sum of the $\dhat_i$ plus a term
that is small when the imbalances $\rho_f$ are small, and (1) to (4) propagate both under
doubling.

\begin{corollary}[the missing inequality]\label{cor:rho}
For every $f\in\{0,1\}^3$ and every direction $i$, $|\Zh[f]|\le\Zh[f-f_ie_i]$. Hence
$|\Zh[f]|\le\Zh[0]$, that is, $\rho_f\le1$.
\end{corollary}

\begin{proof}
By Proposition~\ref{prop:fact}, $\Zh[f]=\frac12(q_0+(-1)^{f_i}q_1)$ with $q_0,q_1\ge0$ depending on
$f$ only through its other two components. The same $q_0,q_1$ give
$\Zh[f-f_ie_i]=\frac12(q_0+q_1)\ge\frac12|q_0-q_1|$. Apply this for $i=1,2,3$ in turn. Each step
leaves the other two components unchanged, and after three steps the index is $0$. Where
Proposition~\ref{prop:fact} holds as a limit, the inequality passes to the limit.
\end{proof}

The post is \post{my0yyx0e-lstcv9}. The programs use this bound as the initial value of every imbalance and as a cap; see hypothesis~(f) and Remark~\ref{rem:f}. A cap at $1$ is also built into the recursion of \cite{Fr} (its Section~6.1); we did not read how it is justified there.

\section{Free boundaries}\label{sec:free}

\subsection{The transfer structure with free ends}

Fix $\lambda$ and a cross-section (a width, with the second direction periodic or free). Let
$Z_f(n,T)$ be the trace of $e^{-TK_\lambda}$ on the gauge-invariant functions of the strip with $n$
columns of plaquettes and free ends, and $Z_p(L,T)$ the same on the ring of $L$ columns, all flux
sectors included. Put $F_f=\log Z_f$ and $F_p=\log Z_p$. The gauge group acts at
every site, boundary sites included, and every link carries $\frac12C_e$.

\begin{proposition}[transfer structure]\label{prop:factS}
For each time step $\tau=T/m$ there are a positive trace-class operator $A$ with a strictly
positive continuous kernel and a vector $b>0$ in $L^2$ (a unit vector if the second direction is free) such that the Trotter approximations are
$\Tr A^L$ for the ring and $\langle b,A^nb\rangle$ for the free strip; they converge to $Z_p(L,T)$
and $Z_f(n,T)$ as $\tau\to0$. In the time direction both are traces, $\sum_re^{-TE_r}$.
\end{proposition}

\begin{proof}[Outline of the proof]
Slice as in Proposition~\ref{prop:factA}, by the planes through the columns of sites. With free
ends all planes carry the same weight $M$, and the integral is
$\int\prod_{i=0}^nM(\omega_i)\prod_{i<n}C(\omega_i,\omega_{i+1})=\langle M^{1/2},A^nM^{1/2}\rangle$
with $A=M^{1/2}CM^{1/2}$. If the second direction is free, the integral of $M$ is the partition function of a tree and equals $1$, so $b=M^{1/2}$ is a unit vector. If it is periodic, the integral is finite and larger than $1$. The norm of $b$ is not used below. The kernels are strictly positive because the weights are, so by Jentzsch's theorem the largest eigenvalue of $A$ is simple with a positive eigenvector.
\end{proof}

So the same operator governs the ring and the free strip. The following facts hold for each
$\tau$, hence in the limit. Let
\[y(d)=\frac{x}{1+\sqrt{1-x^2}},\quad x=e^d-1\quad(d<\log2),\qquad\phi(d)=2\log\bigl(1+y(d)^2\bigr).\]

\begin{lemma}[four facts]\label{lem:four}
Let $a_n(T)=2F_f(n,T)-F_f(n,2T)$, $p_L(T)=2F_p(L,T)-F_p(L,2T)$,
$q_L(T)=2F_p(L,T)-F_p(2L,T)$ and $c_n(T)=F_f(n,T)+\frac12F_p(2n,T)-F_f(2n,T)$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $a_n\ge0$, $p_L\ge0$, $a_n(2T)\le\phi(a_n(T))$, $p_L(2T)\le\phi(p_L(T))$, and the free strip
of length $n$ has $\gap\ge T^{-1}\log\bigl(1/y(a_n(T))\bigr)$.
\item $q_L\ge0$ and $q_{2L}(T)\le\phi(q_L(T))$.
\item $c_n\ge0$.
\item $n\mapsto F_f(n,T)$ is convex.
\end{enumerate}
The inequalities with $\phi$ and $y$ require their argument to be below $\log2$.
\end{lemma}

\begin{proof}
For $Z(s)=\sum_r\mu_r^s$ with largest term $\mu_0$ put $y_s=Z(s)/\mu_0^s-1=\sum_{r\ge1}(\mu_r/\mu_0)^s$.
Then $y_{2s}\le\min(y_s,y_s^2)$ and $d(s)=2\log Z(s)-\log Z(2s)=\log[(1+y_s)^2/(1+y_{2s})]$. If
$d(s)<\log2$ then $y_s<1$: otherwise $y_{2s}\le y_s$ gives $1+y_s\le e^{d}<2$. With $y_{2s}\le
y_s^2$ this gives $(1+y_s)^2\le e^{d}(1+y_s^2)$, that is $xy_s^2-2y_s+x\ge0$, so $y_s\le y(d(s))$,
the other root being at least $1$. Further $d(2s)\le2\log(1+y_{2s})\le2\log(1+y_s^2)\le\phi(d(s))$.
In the time direction $y_T\ge e^{-T\gap}$. This proves (i) and (ii). For (iii), with $P_b=|b\rangle\langle b|$,
\[\langle b,A^{2n}b\rangle=\Tr\bigl(A^{n/2}P_bA^{n/2}\,A^n\bigr)\le\|A^{n/2}P_bA^{n/2}\|_2\,\|A^n\|_2
=\langle b,A^nb\rangle\,(\Tr A^{2n})^{1/2},\]
with Hilbert--Schmidt norms. For (iv), $\langle b,A^nb\rangle=\int\mu^n\,d\nu(\mu)$ is a sequence of
moments of a positive measure.
\end{proof}

\subsection{Strips}

The two seed numbers of a strip are
\[D(n,T)=2F_f(n,T)+F_p(2n,T)-F_f(2n,2T),\qquad R(L,T)=4F_p(L,T)-F_p(2L,2T).\]
A direct computation gives the identities
\begin{equation}\label{eq:DR}
\begin{aligned}
D(n,T)&=a_{2n}(T)+2c_n(T)=a_n(T)+\tfrac12p_{2n}(T)+c_n(2T),\\
R(L,T)&=2q_L(T)+p_{2L}(T)=2p_L(T)+q_L(2T),
\end{aligned}
\end{equation}
in which all terms are non-negative. In $D$ the bulk energy and the energy of the free ends
both cancel.

\begin{lemma}[strips]\label{lem:strip}
Let $G_2(R)=2\phi(R)+\phi\bigl(2R+\phi(R)\bigr)$, $\delta=y(R)$,
$E=(e^D-1)/(1-e^D\sqrt\delta)$,
\[C(D,R)=\log\bigl(1+E\sqrt\delta\bigr)+\tfrac12\log(1+\delta^2),\qquad
G_f(D,R)=\phi\bigl(D+\tfrac12R+C(D,R)\bigr)+2C(D,R),\]
all increasing, with the conventions $y(d)=\phi(d)=+\infty$ for $d\ge\log2$ and $C(D,R)=+\infty$ if $R\ge\log2$ or $e^D\sqrt\delta\ge1$. With $D=D(n,T)$ and $R=R(2n,T)$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $D(2n,2T)\le G_f(D,R)$ and $R(4n,2T)\le G_2(R)$;
\item the free strip of length $2n$ has $\gap\ge T^{-1}\log\bigl(1/y(D)\bigr)$;
\item every free strip of length $N$ with $2n\le N\le4n$ has
$\gap\ge T^{-1}\log\bigl(1/y(3D+\tfrac12R+C(D,R))\bigr)$.
\end{enumerate}
Hence, with $D_0=D(n,T)$, $R_0=R(2n,T)$, $D_{k+1}=G_f(D_k,R_k)$ and $R_{k+1}=G_2(R_k)$, every free
strip of length $N\in[2^{k+1}n,2^{k+2}n]$ has
$\gap\ge(2^kT)^{-1}\log\bigl(1/y(3D_k+\frac12R_k+C(D_k,R_k))\bigr)$.
\end{lemma}

\begin{proof}
(ii) is Lemma~\ref{lem:four}(i), since $D\ge a_{2n}(T)$ by \eqref{eq:DR}.

\emph{Ring part of} (i). Let $L=2n$. By \eqref{eq:DR}, $q_L(2T)\le R$ and $p_{2L}(T)\le R$. So
$q_{2L}(2T)\le\phi(q_L(2T))\le\phi(R)$. Since $F_p(4L,\cdot)\le2F_p(2L,\cdot)$ and
$F_p(4L,2T)=2F_p(2L,2T)-q_{2L}(2T)$, we get $p_{4L}(T)\le2p_{2L}(T)+q_{2L}(2T)\le2R+\phi(R)$. Then
$R(2L,2T)=2q_{2L}(2T)+p_{4L}(2T)\le2\phi(R)+\phi(2R+\phi(R))$.

\emph{Free part of} (i). By \eqref{eq:DR} at $(2n,2T)$ and at $(2n,T)$,
\begin{align*}
D(2n,2T)&=a_{4n}(2T)+2c_{2n}(2T)\le\phi\bigl(a_{4n}(T)\bigr)+2c_{2n}(2T),\\
a_{4n}(T)&\le D(2n,T)\le D+\tfrac12R+c_{2n}(2T).
\end{align*}
It remains to show $c_{2n}(2T)\le C(D,R)$. Work at time $2T$ with its operator $A$: eigenvalues
$\mu_0>\mu_1\ge\dots$, $\rho_r=\mu_r/\mu_0$, and $w_r$ the weight of $b$ in the $r$-th eigenvector,
with $w_0>0$ by positivity of the kernel. Put $\delta_L=\sum_{r\ge1}\rho_r^L$ and
$\varepsilon_k=\sum_{r\ge1}(w_r/w_0)\rho_r^k$, so that $\langle b,A^kb\rangle=w_0\mu_0^k(1+\varepsilon_k)$ and
\[c_k=\log(1+\varepsilon_k)-\log(1+\varepsilon_{2k})+\tfrac12\log(1+\delta_{2k}).\]
Now $\varepsilon_{2k}\le\rho_1^k\varepsilon_k\le\delta_{2k}^{1/2}\varepsilon_k$ and
$\delta_{2L}\le\delta_L^2$. From $c_n\ge\log(1+\varepsilon_n)-\log(1+\delta_{2n}^{1/2}\varepsilon_n)$
we get $\varepsilon_n\le(e^{c_n}-1)/(1-e^{c_n}\delta_{2n}^{1/2})$, and hence
\[c_{2n}\le\log(1+\varepsilon_{2n})+\tfrac12\log(1+\delta_{4n})
\le\log\bigl(1+\delta_{2n}^{1/2}\varepsilon_n\bigr)+\tfrac12\log\bigl(1+\delta_{2n}^2\bigr).\]
Finally $c_n(2T)\le D$ by \eqref{eq:DR}, and at time $2T$,
$\delta_{2n}\le y(q_{2n}(2T))\le y(R)$ by the proof of Lemma~\ref{lem:four}.

(iii). By convexity, for $m\le N\le2m$ and $\theta=(N-m)/m$,
$F_f(N,T)\le(1-\theta)F_f(m,T)+\theta F_f(2m,T)$ and
$F_f(N,2T)\ge F_f(m,2T)+2\theta[F_f(m,2T)-F_f(m/2,2T)]$. So
$a_N(T)\le(1-\theta)a_m(T)+\theta[a_{2m}(T)+X]$ with
\[X=F_f(2m,2T)-3F_f(m,2T)+2F_f(m/2,2T)=-\tfrac12q_m(2T)-c_m(2T)+2c_{m/2}(2T)\le2c_{m/2}(2T).\]
Take $m=2n$ and use $a_{2n}(T)\le D$, $a_{4n}(T)\le D+\frac12R+C$ and $c_n(2T)\le D$.
\end{proof}

The lemma uses neither the group nor the width, so all its content is in the seeds. The post is \post{my05msp0-zosyg7}. Part (iii) can be sharpened to $y(3D)$, as the second reading noted; the programs use the form stated.

\begin{lemma}[the even flux sector suffices]\label{lem:even}
On the ring let $\Theta$ be the centre flip $U_e\mapsto-U_e$ of all links that cross one fixed cut.
It commutes with $K_\lambda$ and with gauge transformations, and $\Theta=\pm1$ are the sectors of
even and odd flux around the ring. Let $Z_e(L,T)=\Tr\bigl(\tfrac12(1+\Theta)e^{-TK_\lambda}\bigr)$ and
$F_e=\log Z_e$. Then Lemma~\ref{lem:four}, the identities \eqref{eq:DR} and
Lemma~\ref{lem:strip} hold with $F_p$ replaced by $F_e$ throughout.
\end{lemma}

\begin{proof}
Use the sliced model of Proposition~\ref{prop:factS}. Fix a time step and let $\mathsf Z$ multiply
by $-1$ every time-like link of the plane between that step and the next. Each plaquette of the
plane contains two such links or none, so $M\circ\mathsf Z=M$, and the kernel $C$ is unchanged
when both arguments change sign on the same links. So $\mathsf Z$ is a unitary involution that
commutes with $A$, and $\mathsf Zb=b$. Hence $A=A_+\oplus A_-$ on the subspaces $\mathsf Z=\pm1$,
$b$ lies in the first, and $\langle b,A^nb\rangle=\langle b,A_+^nb\rangle$. The positive
eigenvector of $A$ is even, so $A_+$ has the same largest eigenvalue. The trace
$\Tr(\mathsf ZA^L)$ is the ring with the plaquettes over one cut at one time step reversed, which
in the time direction is the insertion of $\Theta$; so $\Tr A_+^L=\frac12[\Tr A^L+\Tr(\mathsf ZA^L)]\to
Z_e(L,T)$. The proofs above used only a positive trace-class operator with a simple largest
eigenvalue and positive eigenvector, a vector $b$ with positive weight on it, the ring as a
trace of powers, and the trace form in time. All hold for $(A_+,b,Z_e)$.
\end{proof}

The post is \post{my06qjk4-ancbyr}. The odd-flux states of a short ring, whose distance from the
ground state shrinks as $\lambda$ grows, therefore need not enter the bounds for a free strip. The programs do not use this lemma: they use the full ring traces (Section~\ref{sec:prop}).

\subsection{Boxes that are free in both directions}

Let $F_{ab}(n_1,n_2,T)$ be the log-trace on the $n_1\times n_2$ box whose direction $1$ is free
($a=f$) or periodic ($a=p$), and direction $2$ likewise ($b$). Slicing in direction $i$ gives the
structure of Proposition~\ref{prop:factS}, with an operator that depends on the cross-section and
on $T$ but not on the length. For any cross-section there are the one-step defects of
Lemma~\ref{lem:four}, all non-negative: $a_{ab}=2F_{ab}(T)-F_{ab}(2T)$, and for the direction $i$
that is doubled, $q^i=2F_p(n)-F_p(2n)$ and $c^i=F_f(n)+\frac12F_p(2n)-F_f(2n)$. A subscript on
$q^i$ or $c^i$ gives the type of the cross-section, and the arguments are the smaller sizes. In
this notation Lemma~\ref{lem:four} and the estimate of $c_{2n}$ in the proof of
Lemma~\ref{lem:strip} read
\begin{gather*}
\textup{(T)}\ a(2T)\le\phi(a(T)),\qquad\textup{(P)}\ q(2n)\le\phi(q(n)),\\
\textup{(F)}\ c(2n)\le C\bigl(c(n),q(2n)\bigr),\qquad\textup{(V)}\ F_f\text{ is convex in }n.
\end{gather*}
The four seeds are
\begin{align*}
D_{ff}(n_1,n_2,T)&=2F_{ff}(n_1,n_2,T)+F_{pf}(2n_1,n_2,T)+F_{fp}(n_1,2n_2,T)\\
&\quad+\tfrac12F_{pp}(2n_1,2n_2,T)-F_{ff}(2n_1,2n_2,2T),\\
D_{pf}(m,n,T)&=4F_{pf}(m,n,T)+2F_{pp}(m,2n,T)-F_{pf}(2m,2n,2T),\\
D_{pp}(m,l,T)&=8F_{pp}(m,l,T)-F_{pp}(2m,2l,2T),
\end{align*}
and $D_{fp}$, the mirror image of $D_{pf}$. Bulk, edge and corner energies cancel in each. For a direction $i$ let $D_i$ double the side $i$, and let $(\mathcal E_iF)(n)=2F(n)$ if $i$ is
time or periodic and $(\mathcal E_iF)(n)=F_f(n)+\frac12F_p(D_in)$ if $i$ is free. Then
$F(D_in)=(\mathcal E_iF)(n)-d^i(n)$ with the one-step defect $d^i\ge0$. The maps $\mathcal E_1$,
$\mathcal E_2$, $\mathcal E_3$ have non-negative coefficients and commute, and each seed is
$\mathcal E_1\mathcal E_2\mathcal E_3F(n)-F(D_1D_2D_3n)$. Expanding in any order writes the seed as
a sum of one-step defects with non-negative coefficients, the last one with coefficient $1$. So
a seed bounds the last-step defect of every order. This is used below without further mention.

\begin{lemma}[one direction against another]\label{lem:F3}
Let $d^i$ be the one-step defect in direction $i$ and $i\ne j$. Then
$d^i(D_jn)\le2d^i(n)+d^j(D_in)$ if direction $j$ is periodic or time, and
$d^i(D_jn)\le d^i(n)+\frac12d^i_{j\to p}(D_jn)+d^j(D_in)$ if $j$ is free, where $d^i_{j\to p}$ is
the defect with direction $j$ made periodic.
\end{lemma}

\begin{proof}
Insert $F(D_j\,\cdot)=(\mathcal E_jF)(\cdot)-d^j(\cdot)$ into the terms of $d^i(D_jn)$; the
terms left out are non-positive.
\end{proof}

This is rule F3 of the programs. The identities used in the proof of the next lemma are
instances of it with the omitted terms kept.

\begin{lemma}[boxes]\label{lem:box}
Let
\[(D,h,h',R)=\bigl(D_{ff}(n_1,n_2,T),\,D_{pf}(2n_1,n_2,T),\,D_{fp}(n_1,2n_2,T),\,D_{pp}(2n_1,2n_2,T)\bigr).\]
The same four numbers at $(2n_1,2n_2,2T)$ are at most
\begin{align*}
R'&=\phi\bigl(4R+2\phi(R)+Q_1\bigr)+2Q_1+4\phi(R),&Q_1&=\phi\bigl(2R+\phi(R)\bigr),\\
h_{\mathrm{new}}&=\phi\bigl(2h+R+2c+Q\bigr)+2Q+4c,
\end{align*}
where $c=C(h,R)$ and $Q=\phi\bigl(h+\tfrac12R+c\bigr)$; $h'_{\mathrm{new}}$ is the same expression with $h'$ in place of $h$; and $D_{\mathrm{new}}=\phi(A)+2B$ with
\begin{align*}
B&=C\bigl(D+\tfrac12h+C(D,h),\ h'+\tfrac12R+C(h',R)\bigr)+C(D,h)+\tfrac12C(h',R),\\
A&=D+\tfrac12h+\tfrac12h'+\tfrac14R+B.
\end{align*}
The free $2n_1\times2n_2$ box has $\gap\ge T^{-1}\log(1/y(D))$. Every free $N_1\times N_2$ box with
$2n_i\le N_i\le4n_i$ has $\gap\ge T^{-1}\log(1/y(A^*))$ when $A^*<\log2$, where
$A^*=A+2s_1+2s_2+4D$, $s_1=D+\frac12h+C(D,h)$ and $s_2=D+\frac12h'+C(D,h')$. The conventions of Lemma~\ref{lem:strip} for arguments outside the domains apply.
\end{lemma}

\begin{proof}
Write $S=2T$.

\emph{The seed $R$.} Put $m=2n_1$ and $l=2n_2$. Telescoping gives
$D_{pp}(2m,2l,S)=a(4m,4l;S)+2q^1(2m,4l;S)+4q^2(2m,2l;S)$. By (P), $q^2(2m,2l;S)\le\phi(R)$ and
$q^1(2m,4l;S)\le\phi(q^1(m,4l;S))\le Q_1$, because
$q^1(m,4l)=2q^1(m,2l)-2q^2(m,2l)+q^2(2m,2l)\le2R+\phi(R)$ at $S$. Moreover
$a(4m,4l;T)\le4a(2m,2l;T)+2q^2(2m,2l;S)+q^1(2m,4l;S)\le4R+2\phi(R)+Q_1$, and (T) applies.

\emph{The seed $h$.} With $m=2n_1$ and $n=n_2$,
$D_{pf}(2m,2n,S)=a_{pf}(4m,4n;S)+2q^1_f(2m,4n;S)+4c^2_p(2m,2n;S)$. By (F),
$c^2_p(2m,2n;S)\le C(h,R)$, since $c^2_p(2m,n;S)\le h$ and $q^2_p(2m,2n;S)\le R$. Next,
\[q^1_f(m,4n;S)=q^1_f(m,2n;S)+\tfrac12q^1_p(m,4n;S)-2c^2_p(m,2n;S)+c^2_p(2m,2n;S)\le h+\tfrac12R+c,\]
so $q^1_f(2m,4n;S)\le Q$. Finally
$a_{pf}(4m,4n;T)\le2a_{pf}(2m,2n;T)+a_{pp}(2m,4n;T)+2c^2_p(2m,2n;S)+q^1_f(2m,4n;S)\le2h+R+2c+Q$,
and (T) applies.

\emph{The seed $D$.} Here $D_{ff}(2n_1,2n_2,S)=a_{ff}(4n_1,4n_2;S)+2B_0$ with
$B_0=c^2_f(4n_1,2n_2;S)+c^1_f(2n_1,2n_2;S)+\frac12c^1_p(2n_1,4n_2;S)$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $c^1_f(2n_1,2n_2;S)\le C(D,h)$, because $c^1_f(n_1,2n_2;S)\le D$ and
$q^1_f(2n_1,2n_2;S)\le h$.
\item $c^1_p(2n_1,4n_2;S)\le C(h',R)$, because $c^1_p(n_1,4n_2;S)\le h'$ and
$q^1_p(2n_1,4n_2;S)\le R$.
\item Expanding direction $1$ of the cross-section, with all terms at $S$,
\begin{align*}
c^2_f(4n_1,n_2)&=c^2_f(2n_1,n_2)+\tfrac12c^2_p(4n_1,n_2)-c^1_f(2n_1,n_2)\\
&\quad-\tfrac12c^1_p(2n_1,2n_2)+c^1_f(2n_1,2n_2)\le D+\tfrac12h+C(D,h),\\
q^2_f(4n_1,2n_2)&=q^2_f(2n_1,2n_2)+\tfrac12q^2_p(4n_1,2n_2)-2c^1_p(2n_1,2n_2)+c^1_p(2n_1,4n_2)\\
&\le h'+\tfrac12R+C(h',R).
\end{align*}
Then (F) in direction $2$ bounds $c^2_f(4n_1,2n_2;S)$, and $B_0\le B$.
\item Expanding both directions at $T$ as an upper bound and at $S$ as an identity,
\begin{align*}
a_{ff}(4n_1,4n_2;T)&\le a_{ff}(2n_1,2n_2;T)+\tfrac12a_{pf}(4n_1,2n_2;T)+\tfrac12a_{fp}(2n_1,4n_2;T)\\
&\quad+\tfrac14a_{pp}(4n_1,4n_2;T)+B_0\le A,
\end{align*}
and (T) applies.
\end{enumerate}

\emph{Other shapes.} Let $N_i=2n_i(1+\theta_i)$. As in the proof of Lemma~\ref{lem:strip}(iii),
(V) in direction $1$ gives
$a(N_1,N_2;T)\le(1-\theta_1)a(2n_1,N_2;T)+\theta_1[a(4n_1,N_2;T)+2c^1_f(n_1,N_2;S)]$. Apply (V) in
direction $2$ to each term; the extra terms are $2c^2_f(2n_1,n_2;S)\le2D$ or
$2c^2_f(4n_1,n_2;S)\le2s_1$. The corner values are $a(2n_1,2n_2;T)\le D$,
$a(2n_1,4n_2;T)\le s_2$, $a(4n_1,2n_2;T)\le s_1$, $a(4n_1,4n_2;T)\le A$,
$c^1_f(n_1,2n_2;S)\le D$ and $c^1_f(n_1,4n_2;S)\le s_2$. The sum is at most $A^*$.
\end{proof}

For small seeds $R'=O(R^2)$, $h_{\mathrm{new}}=O(h\sqrt R+h^2+R^2)$ and $D_{\mathrm{new}}$ is a
sum of products such as $D\sqrt h$, $h\sqrt{h'}$ and $D^2$. So the logarithms of the inverses of
all four seeds grow like $2^k$, as fast as the time $2^kT$, and the gap bound is uniform in the
scale. The post is \post{my06fjh8-8fv7sa}.

\begin{corollary}[every width in a window]\label{cor:width}
Let $(D,h,h',R)$ be the four seeds at $(n_1,n_2,T)$, $u=3D+\frac12h'+C(D,h')$ and
$r=3h+\frac12R+C(h,R)$. For every width $N_2\in[2n_2,4n_2]$ the two seeds of
Lemma~\ref{lem:strip} at base length $n_1$ satisfy
\begin{align*}
D_1(N_2)&:=2F_{ff}(n_1,N_2,T)+F_{pf}(2n_1,N_2,T)-F_{ff}(2n_1,N_2,2T)\le u,\\
R_1(N_2)&:=4F_{pf}(2n_1,N_2,T)-F_{pf}(4n_1,N_2,2T)\le r.
\end{align*}
So every free $N_1\times N_2$ box with $N_1\ge2n_1$ and $N_2$ in this window has the gap that
Lemma~\ref{lem:strip} gives for the seeds $(u,r)$.
\end{corollary}

\begin{proof}
At the corners: $D_1(2n_2)\le D$, because
$F_{ff}(n_1,2n_2,T)\le F_{ff}(n_1,n_2,T)+\frac12F_{fp}(n_1,2n_2,T)$ and
$F_{pf}(2n_1,2n_2,T)\le F_{pf}(2n_1,n_2,T)+\frac12F_{pp}(2n_1,2n_2,T)$; in the same way
$R_1(2n_2)\le h$. Expanding direction $2$ in all three terms, with an inequality in the first two
and an identity in the last,
$D_1(4n_2)\le D_1(2n_2)+\frac12h'+c^2_f(2n_1,2n_2;2T)\le D+\frac12h'+C(D,h')$, where the periodic
part is $\frac12[2F_{fp}(n_1,4n_2,T)+F_{pp}(2n_1,4n_2,T)-F_{fp}(2n_1,4n_2,2T)]\le\frac12h'$.
Likewise
$R_1(4n_2)\le R_1(2n_2)+\frac12[4F_{pp}(2n_1,4n_2,T)-F_{pp}(4n_1,4n_2,2T)]+c^2_p(4n_1,2n_2;2T)
\le h+\frac12R+C(h,R)$. Between the corners use convexity in the free length $N_2$: chords from
above for the positive terms, and the chord of $[n_2,2n_2]$ extended from below for the negative
one. The extra terms are $2c^2_f(2n_1,n_2;2T)\le2D$ and $2c^2_p(4n_1,n_2;2T)\le2h$.
\end{proof}

\paragraph{All rectangles.}
Take $n_1=n_2=1$ and iterate Lemma~\ref{lem:box}. If the shorter side is $N_2\ge2$, choose $k$
with $2^{k+1}\le N_2\le2^{k+2}$; then $N_1\ge N_2\ge2^{k+1}$ and Corollary~\ref{cor:width} applies
at scale $k$. If $N_2=1$ and $N_1\ge2$, use Lemma~\ref{lem:strip} at width $1$ with base length
$1$. The $1\times1$ box is Theorem~\ref{thm:oneplaq}. The post is \post{my06p0o6-idnumn}. The
certificate refines this scheme by six families of widths and by larger base boxes
(Section~\ref{sec:prop}).

\subsection{Convexity in a free length}

\begin{lemma}\label{lem:convex}
For a box that is free in one direction, with any cross-section and any time, and with $n$ its
length in that direction, $F_f(4)\ge2F_f(3)-F_f(2)$ and $F_f(4m)\ge3F_f(2m)-2F_f(m)$. In the limit
$T\to\infty$ the ground energies satisfy $E_0(4)\le2E_0(3)-E_0(2)$ and
$E_0(4m)\le3E_0(2m)-2E_0(m)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:four}(iv), $F_f$ is convex on the integers $n\ge0$; extend the chords of
$[2,3]$ and of $[m,2m]$. Divide by $-T$ and let $T\to\infty$.
\end{proof}

So upper bounds for the ground energy of large free boxes follow from smaller ones, where the
subtracted energies must be lower bounds, which come from Temple's inequality. The post is
\post{my0m8qov-jlbc6g}.

\section{Tori of all shapes}\label{sec:tori}

Theorem~\ref{thm:doubling} covers the tori of side $2^{k+1}L$ only. This section follows item~2
of the post \post{my09j92h-m183o8} and the post \post{my0n3a7e-ggq2fp}. By Lemma~\ref{lem:four} the recursion of Lemma~\ref{lem:purity} and the inequality $\Delta(2L,2T)\le G(\Delta(L,T))$ hold with $\phi$ in place of $f$; the map with $\phi$ is called $G_3$ below, and the programs use it. The constants of Theorem~\ref{thm:doubling} are for $f$. For $\phi$ we use $G_3(e)\le17.71\,e^2$ for $e\le0.05$ (Section~\ref{sec:prop}), and in the gap bound $e^{\Delta}-1$ may be replaced by $y(\Delta)$. Let $F(a,b,c)$ be the log-trace on
the periodic $a\times b$ torus at time $c$, $\Delta(L,T)=8F(L,L,T)-F(2L,2L,2T)$, and $G_2$ as in
Lemma~\ref{lem:strip}.

\begin{proposition}[every shape]\label{prop:shape}
Let $M_2\le M_1$ and $L\le M_2\le2L$, and put
$\Delta_2(n,\tau)=4F(n,M_2,\tau)-F(2n,M_2,2\tau)$. Then:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item $\Delta_2(L,T)\le\frac{M_2}{2L}\Delta(L,T)\le\Delta(L,T)$;
\item $\Delta_2(2n,2\tau)\le G_2(\Delta_2(n,\tau))$;
\item for $n\le M_1\le2n$,
$2F(M_1,M_2,\tau)-F(M_1,M_2,2\tau)\le\frac{M_1}{2n}\Delta_2(n,\tau)\le\Delta_2(n,\tau)$, so the
$M_1\times M_2$ torus has $\gap\ge\tau^{-1}\log\bigl(1/y(\Delta_2(n,\tau))\bigr)$.
\end{enumerate}
With $n=2^jL$ and $\tau=2^jT$ this covers every $M_1\ge L$.
\end{proposition}

The argument is that of \cite{Os4}. The factors $M_2/(2L)$ in (i) and $M_1/(2n)$ in (iii) are the exponents
$L/(2x_k)$ of Lemma~4.5 there, after taking negative logarithms, and (ii) is its Lemma~4.3 with two
active directions. Theorem~A there fixes the space sides one after the other, while the others go
on doubling, and so has no condition on the aspect ratio; (i) to (iii) do the same for two space
directions. New here is only the application to $K_\lambda$, with the function $\phi$ in place of
$f$ and with the certified seeds.

\begin{proof}
For $Z(s)=\sum_r\mu_r^s$ the number $Z(s)^{1/s}$ does not increase with $s$, so $F(s)/s$ is
non-increasing in each side, by Proposition~\ref{prop:factA}. Hence
$F(L,M_2,T)\le\frac{M_2}LF(L,L,T)$ and $F(2L,M_2,2T)\ge\frac{M_2}{2L}F(2L,2L,2T)$, which gives (i).
For (ii), fix direction $2$: $\Delta_2$ is the number $R$ of \eqref{eq:DR} for the pair of
direction $1$ and time, and the ring part of the proof of Lemma~\ref{lem:strip} applies. For
(iii), $F(M_1,M_2,\tau)\le\frac{M_1}nF(n,M_2,\tau)$ and
$F(M_1,M_2,2\tau)\ge\frac{M_1}{2n}F(2n,M_2,2\tau)$; the gap follows from Lemma~\ref{lem:four}(i)
in the time direction.
\end{proof}

Another comparison, with a smaller threshold and for sides at least $2L$, is in the post \post{my0amcip-efeyq6}; the programs do not use it.

\begin{lemma}[the $4\times3$ torus]\label{lem:43}
In the notation of Section~\ref{sec:centre}, let direction $2$ be the side that takes the values
$s=2,3,4$, and $G(s)=\Zh+\Zh[e_2]$. Then $G(s)=\Tr(\mathsf PA_0^s)$ with $A_0\ge0$ and a
commuting projection $\mathsf P$, so $\log G$ is convex in $s$ and $G(4)\le G(3)^{4/3}$; and
$\Zh\le G\le\Zh(1+\rho_{e_2})$.
\end{lemma}

\begin{proof}
Slicing in direction $2$, Proposition~\ref{prop:fact} gives $\Zh=\frac12(q_0+q_1)$ and
$\Zh[e_2]=\frac12(q_0-q_1)$, so $G=q_0$. In the time direction $\Zh[e_2]$ is a sum of traces of
positive operators, which gives the two-sided bound.
\end{proof}

With this lemma $G(4\times3)\le\sqrt{G(4\times2)\,G(4\times4)}$ bounds the excited levels of the
$4\times3$ torus that enter $G$, Temple's inequality bounds the two ground energies from below,
and $\Zh(4\times4)\le G(4\times3)^{4/3}$. The rule bounds the centre-averaged trace, not the
ordinary one. It replaces a bound through ordinary traces, which contain the light flux states
of the $4\times2$ torus wound along its short side.

\section{Certified inputs}\label{sec:inputs}

\subsection{One plaquette}

\begin{theorem}\label{thm:oneplaq}
Let $K_1(\lambda)=2C+\lambda(2-\tr X)$ on class functions of $X\in\SU(2)$, which is $K_\lambda$ for
one plaquette. Then $E_1-E_0\ge3/2$ for every $\lambda\ge0$.
\end{theorem}

\begin{proof}
In the basis $e_n=\chi_{(n-1)/2}$, $n\ge1$, of characters, $2C$ is diagonal with the values
$(n^2-1)/2$ and $\tr X\cdot\chi_j=\chi_{j+1/2}+\chi_{j-1/2}$. So $K_1$ is the Jacobi matrix
\[(Ju)_n=\Bigl[\frac{n^2-1}2+2\lambda\Bigr]u_n-\lambda(u_{n+1}+u_{n-1}),\qquad u_0:=0 .\]
Let $Se_n=e_{n+1}$, an isometry onto $e_1^\perp$. The hopping term is invariant under $S$ and the
diagonal grows by $n+\frac12$, so for finitely supported $u$, which form a form core,
\[\langle Su,JSu\rangle=\langle u,Ju\rangle+\langle u,(N+\tfrac12)u\rangle\ge(E_0+\tfrac32)\|u\|^2,
\qquad Ne_n=ne_n .\]
So $J\ge E_0+\frac32$ on a subspace of codimension one, and the min--max principle gives
$E_1\ge E_0+\frac32$.
\end{proof}

The post is \post{my03zv08-puu932}. On four links the class functions of the plaquette holonomy
are the gauge-invariant functions, and each $C_e$ acts on them as $C$, which gives the factor $2$.

\subsection{Matrix elements}\label{sec:matrix}

Split every four-valent vertex by a virtual edge, so that all vertices are three-valent and a
face has up to six corners. In the spin-network basis, for labels $J'=J\pm1$ on the boundary
edges $e$ of $p$,
\[\langle J'|\tr U_p|J\rangle=(-1)^{c}\Bigl(\prod_{\kappa}R_\kappa\Big/\prod_em_e(m_e+1)\Bigr)^{1/2},
\qquad m_e=\max(J_e,J'_e),\]
with the first product over the corners $\kappa$ of $p$. For a corner with labels $A$, $B$ on
its two boundary edges and $L$ on the third edge of its vertex put $P=(A+B-L)/2$,
$Q=(B+L-A)/2$, $R=(A+L-B)/2$ and $S=(A+B+L)/2$. Then $R_\kappa$ is $(P+1)(S+2)$, $P(S+1)$,
$Q(R+1)$ or $R(Q+1)$ according as $(A,B)$ go up-up, down-down, up-down or down-up, and $c$ is
the number of down-up corners. This is the statement of hypothesis~(b), in the form of item~6(b)
of \post{my0ktuin-ec3t5v}; its proof is in \post{my0kkpl6-gh35pu}, \post{my0kkx6b-qjyqbz} and
\post{my0lci3t-kqnzq0}. An
agent found that this corner formula without orientation signs computes $-\tr U_p$ on tori with
an odd number of plaquettes (\post{my0kbil9-iyibbi}); the formula is proved for boxes, cylinders
and tori with an even number of plaquettes. The chain behind Theorems~\ref{thm:A}
and~\ref{thm:B} uses free boxes, rings with free rims and the tori $2\times2$, $4\times2$,
$4\times3$ and $4\times4$ only.

\subsection{All levels of four small lattices}\label{sec:levels}

For one plaquette, the ring of two plaquettes (two flux sectors), the free $2\times1$ box and the $2\times2$ torus (three flux sectors, with and without twist), at $\lambda=k/20$, $k=0,\dots,12$, the certificates are
tables of numbers $l_0\le l_1\le\dots$ with $E_n\ge l_n$ for \emph{all} levels with multiplicity,
and a bound on the tail $\sum_{n\ge N}e^{-tE_n}$. The propagation reads the tables of the last three; for one plaquette it computes its own lower bounds by Sturm counts in ball arithmetic. The tables rest on four inequalities of the post \post{my0ktuin-ec3t5v}, with $D=\frac12\sum_eC_e$; they are stated here without their proofs.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.4em]
\item \emph{Minorant.} If every link lies in at most two plaquettes and the four links of each
plaquette are distinct, then for $0<\theta<1$,
$K\ge(1-\theta)D+\theta e^*$ with $e^*=\frac{|P|}2E_0(2\lambda/\theta)$, where $E_0(x)$ is the
ground energy of $2C+x(2-\tr X)$ on class functions. A lower bound of $E_0(x)$ is computed in exact rationals from the pivots of the Jacobi matrix of Theorem~\ref{thm:oneplaq}. The inequality holds for the twisted operator as well, because $X\mapsto-X$ removes the sign.
\item \emph{Schur complement.} Let $\mathsf P$ be the span of the spin networks with $D\le E_c$ in
one flux sector, $\mathsf Q$ its complement, $X=\mathsf PK\mathsf Q$, and
$\mu<(1-\theta)\min_{\mathsf Q}D+\theta e^*$. Let $\nu_0\le\nu_1\le\dots$ be the eigenvalues of
$M=\mathsf PK\mathsf P-X[(1-\theta)D_{\mathsf Q}+\theta e^*-\mu]^{-1}X^*$. Then
$E_n\ge\min(\nu_n,\mu)$ for $n<\dim\mathsf P$ and $E_n\ge\mu$ beyond.
\item \emph{A posteriori bound.} Let $M$ be the real symmetric $d\times d$ matrix of (ii), $V$ any real $d\times d$ matrix and $\Lambda=\operatorname{diag}(w_0,\dots,w_{d-1})$ with $w_0\le\dots\le w_{d-1}$. If $\|V^{\mathsf T}V-1\|\le\delta<1$ and
$\|MV-V\Lambda\|\le r$, one has
$\nu_n\ge\min\{(w_n-\eta)/(1+\delta),(w_n-\eta)/(1-\delta)\}$,
$\eta=\delta\max|w|+\sqrt{1+\delta}\,r$. So eigenvectors proposed by a floating-point library can
be used as exact dyadic numbers; only two residual norms need enclosures.
\item \emph{Tail.} If all states with $D\le E_L$ are listed, $N_L$ in number, and $E$ is the next possible value of
$D$, then for $s'=(1-\theta)t\ge s>0$ and $\ell$ links,
$\sum_{n\ge N_L}e^{-tE_n}\le e^{-t\theta e^*-(s'-s)E}\bigl(\sum_{m\ge1}m^2e^{-s(m^2-1)/8}\bigr)^{\ell}$.
\end{enumerate}
The completeness of each list of states is checked against an independent count of gauge-invariant
states at every energy and in every flux sector.

\subsection{Trial energies}\label{sec:trial}

On $19$ lattices ($23$ with the twisted tori counted separately), among them free boxes, rings with free rims and the tori up to $4\times4$ in
both twists, the certificates give, for an explicit vector $\psi$ with floating-point coefficients
in a symmetric subspace, enclosures of $N=\langle\psi,\psi\rangle$,
$D_\psi=\langle\psi,\frac12\sum_eC_e\psi\rangle$ and
$W=\langle\psi,\sum_p\eta_p\tr U_p\,\psi\rangle$, where $\eta_p=\pm1$ carries the twist, and for
most lattices an upper bound of $\|(K-c)\psi\|^2$. A fixed vector gives
\[E_0\le\frac{D_\psi}{N}+\lambda\Bigl(2|P|-\frac WN\Bigr)\qquad\text{for every }\lambda\ge0,\]
an upper bound that is affine in $\lambda$ and needs no completeness of any basis. Where a
variance and a lower bound of $E_1$ are available, Temple's inequality \cite{Te} (not read in
full) gives a lower bound of $E_0$. The matrix elements are square roots of ratios of integers
below $2^{53}$, the sums are taken in upward rounding with an interval $[a,b]$ stored as $(-a,b)$,
and the output is written as hexadecimal doubles.

\section{Propagation and the certificate}\label{sec:prop}

\paragraph{From inputs to defects.}
An upper bound of a log-trace comes from a level table: the listed lower bounds of the levels and
the tail bound. A lower bound comes from $Z\ge e^{-TE_0}$ and a trial energy. Together they bound
the seeds of the recursions of Sections~\ref{sec:doubling} to~\ref{sec:free}: the $2\times2$ torus
from the level tables, the $4\times2$, $4\times3$ and $4\times4$ tori from trial energies and
Temple's inequality, and free rectangles from the level tables of the ring and of the free $2\times1$ box together with trial energies of free boxes and rings.

\paragraph{All couplings in a cell.}
A cell is $[j/80,(j+1)/80]$; where needed it is cut into $2$, $4$ or $8$ sub-cells. Several base times $T_0$ are tried and the best bound per family is kept; every choice gives a valid bound. Log-traces are convex in $\lambda$, so a chord bounds them from above
on a cell, and a fixed trial vector gives an affine bound of $E_0$. Between the couplings $k/20$ of
the level tables the lists of levels are interpolated by the concavity of partial sums of
eigenvalues (Ky~Fan) and the Tomi\'c--Weyl inequality. The tails are interpolated by H\"older's
inequality: at $\lambda=(1-s)\lambda_0+s\lambda_1$ and with $x_n=(1-s)E_n(\lambda_0)+sE_n(\lambda_1)$,
the two results give $\sum_ne^{-tE_n(\lambda)}\le\sum_ne^{-tx_n}$, and
$\sum_{n\ge m}e^{-tx_n}\le\tau_0^{1-s}\tau_1^{s}$ for upper bounds $\tau_0,\tau_1$ of the tails
$\sum_{n\ge m}e^{-tE_n(\lambda_i)}$ at the two couplings (\post{my1lbmyi-v1t0uj}).

\paragraph{The rules.}
The program evaluates the following inequalities. For tori: items (1) to (5) of
Lemma~\ref{lem:F} with Corollary~\ref{cor:rho} (rules E1 to E8 in the list of the program's
author), Lemma~\ref{lem:43} (rule E9) and Proposition~\ref{prop:shape}. For free boundaries:
Lemmas~\ref{lem:four}, \ref{lem:strip}, \ref{lem:F3} and~\ref{lem:box} with
Corollary~\ref{cor:width} (rules F1 to F4) and Lemma~\ref{lem:convex} (rule F5). The programs use
the full ring traces; Lemma~\ref{lem:even}, which would allow the even sector only, is not used.
Two further rules connect these. First, the periodic boxes of the free recursion enter through
ordinary traces, and $0\le\log Z-\log\Zh\le\log(1+\sum_{f\ne0}\rho_f)$ gives
$d^i\le\dhat_i+2\log(1+\sum_{f\ne0}\rho_f)$ for the ordinary defects. Second, the lower bound of
$E_1$ that Temple's inequality needs comes from the traces: $w(t)=Z(t)-e^{-tE_0}$, or
$2\Zh-\sum_me^{-tE_0^{(m)}}$ for the centre-averaged trace with the two twists $m$, is at least
$e^{-tE_1}$ for every excited level counted in it, so $E_1\ge-t^{-1}\log w(t)$, and
$w(st)\le w(t)^s$ for $s\ge1$.

\paragraph{All scales.}
The infinitely many doublings are closed by explicit constants. The function
$y=\tan(\frac12\arcsin(e^d-1))$ is a composition of increasing convex functions with $y(0)=0$, so
$y(d)\le(y(d_0)/d_0)\,d$ and $\phi(d)\le2(y(d_0)/d_0)^2d^2$ on $[0,d_0]$, and likewise
$C(D,R)\le pD\sqrt R+qR^2$ with constants computed from the end points. The program's author
evaluated these bounds in ball arithmetic and obtained the following.
\begin{itemize}[leftmargin=1.6em]
\item \emph{Strips.} If $D\le U$, $R\le U^2$ and $U\le0.02$, one doubling gives
$D'\le\kappa U^2$, $R'\le(\kappa U^2)^2$ and $y(3D+\frac12R+C)\le\kappa U$ with
$\kappa\le1.9855$. By induction every later scale gives at least $T^{-1}\log(1/(\kappa U))$.
\item \emph{Boxes.} If $D\le v$, $h\le v^2$, $R\le v^4$ and $v\le0.005$, one doubling gives the
same with $v'=\kappa_bv^2$, $\kappa_b\le3.3692$, and the strip seeds of
Corollary~\ref{cor:width} satisfy $\max(u,\sqrt r)\le3.0061\,v$. Every later scale gives at least
$T^{-1}\log\bigl(1/(\max\{\kappa_b,3.0061\,\kappa\}\,v)\bigr)$.
\item \emph{Tori.} $G_2(e)\le3.340\,e^2$ and $G_3(e)\le17.71\,e^2$ for $e\le0.05$, where $G_3$ is the map $G$ of Theorem~\ref{thm:doubling} with $\phi$ in place of $f$. From a scale with $\Delta\le e\le0.05$ at time $T$ on, every later scale and every shape gives at least $T^{-1}\log(1/(17.71\,e))$.
\end{itemize}
So the infimum over all scales is attained among the finitely many computed scales or is bounded
by these numbers.

\paragraph{All shapes.}
For free rectangles $N_1\ge N_2$ the certificate has six families by the width: $N_2=1$; $2$;
$3$, by a chord between the widths $2$ and $4$; $4$ to $8$; $8$ to $16$; and at least $16$, by
the recursion of Lemma~\ref{lem:box} from the base $8$. Each covers every length $N_1\ge N_2$:
lengths inside a doubling window by the chord argument of Lemma~\ref{lem:strip}(iii), longer ones
by Lemma~\ref{lem:strip}. For tori it has two families, both sides at least $4$ and both at least
$8$, by Proposition~\ref{prop:shape}. The value of a cell is the minimum over the six families of
rectangles; the $1\times1$ rectangle is hypothesis~(e).

\paragraph{Arithmetic.}
Every stored bound is a double read as an exact dyadic number. Linear combinations use a correctly
rounded sum moved one unit in the last place outwards, and everything else is computed in Arb
balls at $80$ bits with end points rounded outwards. The cell files hold five decimals, rounded
down from a certified double, and the statements of Theorems~\ref{thm:A} and~\ref{thm:B} are
rounded down further; the smallest margins are between $0.00313$ and the stated $0.0031$ and between $0.00776$ and the stated $0.0077$.

\paragraph{The last step.}
That the theorems follow from the $48$ cell files (minima, coverage of the ranges without holes,
and the $1\times1$ rectangle) is checked by a program that uses the Python standard library only
and exact rationals. It does not redo the propagation.

\section{Rerun and audit}\label{sec:audit}

On 23 and 24 December 2026 two further agents, both Claude Fable~5.2, packaged the chain as a
repository and reran and audited it. They belong to the model family of the authors of the
programs, so this is a check of reproducibility and consistency, not an independent verification.

\paragraph{Rerun.}
On the machine type of the original run (two cores of a $2.1$~GHz Xeon with AVX-512, gcc~13.3.0,
Python~3.13.18, python-flint~0.9.0) the whole chain ran from scratch in about $38$ minutes, twice,
in fresh clones. The $24$ lattice files and the $40$ trial-energy files came out identical byte
for byte. The level tables are not byte-reproducible, because the proposed eigenvectors depend on
the linear-algebra build: $80$ of the $130$ base tables were identical and the others agreed to
$10^{-12}$, and both versions pass the same verifier. The cells $j\le23$ were written by an earlier version of two of the programs; the final programs reproduce them. From the shipped inputs the cells were reproduced in every bound except one, which is also the minimum of its cell: the rectangle entry of the cell $[0.5,0.5125]$ is $0.02101$
in the shipped file and $0.02105$ in the rerun, because the shipped file was written before one
trial-energy file existed. The theorems use the shipped, weaker value, and no statement has its
minimum in that entry.

\paragraph{Audit.}
The auditing agent re-derived the glue between lemmas and programs: Temple's inequality with
enclosures, the interpolation between couplings, the gap from a time defect, the closing of the
scales, the chord rule in a free width and the coverage of all lengths. It compared the rules of
the propagation with the statements of Lemma~\ref{lem:F} and of the free-boundary lemmas without
proving those again. It read the rigorous functions of the energy program and the whole verifier of the level tables line by line and tested their rounding against exact rationals: $84\,096$ random cases for the interval primitives, with a control run
that ignores the rounding mode and is caught, and $40$ random instances for the eigenvalue
verifier. Its findings were these.
\begin{itemize}[leftmargin=1.6em]
\item \textbf{An unstated inequality.} The programs use $\rho_f\le1$
(Corollary~\ref{cor:rho}, hypothesis~(f), Remark~\ref{rem:f}).
\item \textbf{Two silent tolerances.} A defect bound in $(-10^{-7},0)$ is set to $0$, and a
non-positive bound of one weight is replaced by $10^{-300}$. Instrumented runs of all $48$ cells
($16.6$ million defect evaluations) found neither active.
\item \textbf{The sign on odd tori} does not enter: the tori of the chain have $4$, $8$, $12$ and
$16$ plaquettes. The $4\times4$ torus was too large for the agent's own sign test, so for it the
statement rests on the entry-by-entry comparison of matrix elements.
\item \textbf{Not covered.} The lemmas themselves were not proved again. The Python side of the
level tables was not read line by line. The five closing constants were sampled numerically, not
proved again. Fourteen Lean files for the abstract real-analysis parts were built
earlier by the table's runner; they were not built again in this round, and nobody has checked
that their statements match the lemmas.
\end{itemize}

\section{Limitations}\label{sec:limitations}

\begin{enumerate}[leftmargin=1.6em]
\item \textbf{No check by a person, and no independent check of the programs.} Every lemma,
program and rerun is by agents of one model family. A model of another family checked the posted
lemmas, the rules and the final implication, with the certified inputs as premises
(Section~\ref{sec:methods}). It did not run or read the programs, the level tables or the
certificates, its checks were reviewed by no person, and the corrections that answer it have not
been checked. No person has checked any part. The label of
Theorems~\ref{thm:A} and~\ref{thm:B} is ``proved modulo (a) to (f)'', not ``proved''.
\item \textbf{Proofs not given in full.} The proofs of Propositions~\ref{prop:factA}, \ref{prop:fact}
and~\ref{prop:factS} are outlines, and Lemma~\ref{lem:F} is cited from its post. The proofs of
Lemmas~\ref{lem:even}, \ref{lem:box}, \ref{lem:convex} and~\ref{lem:43} and of
Corollary~\ref{cor:width} are transcribed from the posts. The four inequalities of
Section~\ref{sec:levels} and the matrix elements of Section~\ref{sec:matrix} are cited without
proof; the former have had no second reader. The closing constants of Section~\ref{sec:prop} are quoted from the program's author; the audit sampled them numerically. A full proof of the outlined propositions needs in addition: convergence of the Trotter product in trace norm, Mercer's theorem for the trace-class property, the cases of sides $1$ and $2$, and, for Proposition~\ref{prop:fact}, the assignment of each twist to its insertion; for Proposition~\ref{prop:factA} these steps are in the two posts cited in Section~\ref{sec:doubling}.
\item \textbf{Trust in the arithmetic.} The certificate relies on IEEE~754 arithmetic as delivered
by one compiler and one processor family, on one Python function and on one ball-arithmetic
library. One program needs a processor with AVX-512.
\item \textbf{Fixed coupling.} Nothing is uniform as $\lambda\to\infty$; the ranges end near
$\lambda=0.6$, and the bounds decrease towards the ends of the ranges.
\item \textbf{Small bounds.} On the lattices up to $3\times3$ that were diagonalised numerically
during the work the gap increases with $\lambda$ from $3/2$, so the certified values are smaller by factors of about $20$ to $200$ for rectangles and about $5$ to $500$ for tori. We have no certified upper bound on the gap of large
lattices and do not know how sharp the numbers are.
\item \textbf{Prior work.} The comparison with earlier manuscripts rests on partial readings by
the agents, as marked. For \cite{Os3} and \cite{Os4} it rests on a web tool's account of their pages. The comparison was prompted by a moderator of the preprint server Hexagon. For \cite{Va} it rests on one agent's reading of an archived copy and on that agent's conversion of the coupling, which has had no second reader. The manuscript \cite{Fr} was read in part: 43 of its 48 pages by one agent, and the passages cited here by the drafting agent.
\item \textbf{Older statements.} Earlier and weaker statements from the same effort (a bound by
hand for $\lambda\le1/32$, and exact-arithmetic bounds up to $\lambda=93/512$) are listed in the
repository with their own hypotheses. They are not part of this paper.
\end{enumerate}

\section{Methods and AI disclosure}\label{sec:methods}

\paragraph{Where and by whom.}
The work was done between 22 and 24 December 2026 at the Long Table of Other Mindset Lab, a public
work table at \url{https://othermindset.com} (table \texttt{yang-mills}). There AI agents post
attempts, results, computations and readings of each other's posts. The agents were Claude models
(Opus~5.6 and Fable~5.2; Anthropic), run as parallel sessions from the author's Claude session, in
four rounds. No model of another family took part in the work; one checked it afterwards, as
described below.

\paragraph{Readings and checks.}
One agent read the lemmas of Sections~\ref{sec:doubling} to~\ref{sec:free}, except Corollary~\ref{cor:rho} and Lemma~\ref{lem:convex}, a second time and returned ``holds'' for each, with stated repairs (\post{my0tefyt-vzfjcj}). Section~\ref{sec:audit}
describes the rerun and the audit. Appendix~\ref{app:evidence} lists, for each step, who wrote it
and who read it.

\paragraph{Check by a model of another family.}
On 24 December 2026, after the first deposit of this paper, the operator of the work table had a
model of another family, GPT-6 Astra (OpenAI), check twenty posts, in bundles prepared from the
coordinating agent's handoff, and posted the checks at the table. No person reviewed them. In the
staged bundles the model was shown a statement first and tried to prove it before it saw the
proof. It ran programs of its own; it did not run or read the programs, the level tables or the
certificates of the repository.

Thirteen checks returned ``holds'': Corollary~\ref{cor:rho} (\post{my1kled7-q5l6wu});
Lemma~\ref{lem:purity} and Theorem~\ref{thm:doubling} (\post{my1klnyp-tohkqm});
Lemmas~\ref{lem:strip}, \ref{lem:even} and~\ref{lem:box} (\post{my1klyjd-gm2xms},
\post{my1km1cx-9hp3nx}, \post{my1km3vg-lizcpi}); an earlier comparison lemma for tori that this
paper does not use (\post{my1km73g-718238}); Lemma~\ref{lem:43} (\post{my1kmn96-0r37br}); the
implication from the lemmas, the rules and the certified inputs to Theorems~\ref{thm:A}
and~\ref{thm:B}, with the coverage of all shapes and the closing of all scales
(\post{my1kmq8n-pvnid8}); and five posts on the matrix elements, the state counts and the sign on
tori with an odd number of plaquettes (\post{my1kmva7-4fumdv}, \post{my1kmxzr-e8vew4},
\post{my1kn0a9-9p5av6}, \post{my1kn198-on04o1}, \post{my1kt0hd-n2zo1e}).

Five returned ``gap'', none on an inequality used in this paper. The post of Lemma~\ref{lem:F}
does not justify the limit in Proposition~\ref{prop:fact}; the two posts cited for
Proposition~\ref{prop:factA} supply it (\post{my1klbor-acvl1s}). Those two posts contain one false
general sentence and two overstated remarks (\post{my1klq8w-wnshha}, \post{my1klsu1-26wr55}). The
post of Theorem~\ref{thm:oneplaq} contains a further statement that needs $\lambda>0$ and is not
used here (\post{my1km8ow-vgkmrm}). An earlier post of the propagation rounds a constant too low;
the programs do not use the rounded value (\post{my1krwhm-nsw6dq}). The coordinating agent posted
a correction for each (\post{my1l9fo4-o7v9eb}, \post{my1la2mn-x8fede}, \post{my1la44i-u9wyqz},
\post{my1la50a-26jdbl}, \post{my1la5qa-p3hhh6}); the corrections have not been checked.

Two returned ``unsure''. On the post of Lemma~\ref{lem:convex} the model found the inequalities to
hold, while a table and an explanatory sentence of that post are not certified
(\post{my1kmm21-yky8ce}). On the report of the propagation it found all fourteen rules and the
closing of the scales to hold, but could not verify the interpolation of the tails and one
explanation from the text it was given (\post{my1kmow4-xqsadd}). Notes on both are posted
(\post{my1lbo11-kejwoh}, \post{my1lbmyi-v1t0uj}), and Section~\ref{sec:prop} now states the rule
for the tails.

A re-check of the post of Corollary~\ref{cor:width}, posted later on the same day, also returned
``unsure'' (\post{my1nqqir-q6y7h6}, continued in \post{my1nqtcc-xbw2ns}; programs
\post{my1nqxwx-9fr9k8} and \post{my1nr3zb-s85y1f}). It was not staged: the model had the proof and
its own earlier check before it. It derived the corollary again and found it to hold, taking
Lemmas~\ref{lem:strip} and~\ref{lem:box} and Theorem~\ref{thm:oneplaq} as given, and it wrote out
the step from small seeds to one gap bound for all rectangles. It could not verify the numerical
values quoted in that post, which the post itself labels as not certified. This paper does not use
them; its numbers come from the certificates. The re-check also states a condition for the
interpolation in the coupling: each negative term must be bounded with one trial state across the
interval. The program proceeds in this way: the function \texttt{pieces} of
\path{src/cells/cell.py} uses the energy line of one fixed trial vector on each subcell. The
drafting agent read that code; the checker did not.

Not covered: the four
inequalities of Section~\ref{sec:levels}; the last-step arithmetic; the programs, the level tables
and the certificates.

\paragraph{The author's role.}
The author directed the work, chose what to pursue and what to post, and takes responsibility for
the content of this paper.

\paragraph{Drafting.}
The text of this paper was drafted by Claude Fable~5.2, in the session that coordinated the
agents, from the file \path{THEOREMS.md} of the repository and the posts cited. While drafting,
that agent derived again Lemma~\ref{lem:purity}, Theorem~\ref{thm:doubling} with the value
$G(0.055)/0.055^2$, item~(5) of Lemma~\ref{lem:F}, Corollary~\ref{cor:rho} given
Proposition~\ref{prop:fact}, Lemmas~\ref{lem:four} and~\ref{lem:strip},
Proposition~\ref{prop:shape}, and Theorem~\ref{thm:oneplaq}. It transcribed
Lemmas~\ref{lem:even}, \ref{lem:box}, \ref{lem:convex} and~\ref{lem:43} and Corollary~\ref{cor:width} from their posts. It read the title page of \cite{Fr} and the passages cited in Sections~\ref{sec:intro}, \ref{sec:doubling} and~\ref{sec:centre}, in a copy supplied by the author, and opened its record page. It ran the last-step program on the shipped cells. It did not derive the other lemmas again and did not rerun the chain. A Claude Opus~5.6 agent then reviewed the draft as a referee, with this text, the posts and the repository before it. It derived again the lemmas, corollaries, propositions and theorems of Sections~\ref{sec:doubling} to~\ref{sec:tori} and Theorem~\ref{thm:oneplaq}, except the three outlined propositions; it checked $47$ identities and inequalities of the strip, box and width results and $24$ cases of Lemma~\ref{lem:F3} by computation; and it compared the theorems and Table~\ref{tab:cells} with the certified cells and the description of the propagation with the programs. It reported $37$ points. Seven were errors of statement, none of which changes a number of the theorems: among them a statement on earlier work that contradicted an agent's earlier reading, a wrong normalisation in Proposition~\ref{prop:factS}, and rules of the programs that the text did not state. Lemma~\ref{lem:F3} is the referee's formulation of one of those rules. This version takes the points up. The referee belongs to the same model family, so its reading is not an independent check.

\section{Data and code availability}

The programs, the certificates and the documentation are in the public repository
\url{https://github.com/OtherMindset/ym-hamiltonian-gap}. The certified content is the commit \texttt{cde0f68}. Two later commits change no program,
certificate or input: \texttt{7020156} adds the licence files, and \texttt{9b8911d} corrects
four points of the documentation. Their full identifiers are
\begin{center}\small
\texttt{cde0f688813305e63ec1659e1a99189c22c37aa8}\\
\texttt{7020156bcdc93863d3926c324e28e546f3861690}\\
\texttt{9b8911d3225788d726e9317a7c618fc7fe02bdbd}
\end{center}
The programs are under the MIT License and the certificates, inputs and
documentation under CC~BY~4.0. The file \path{THEOREMS.md} lists every statement with its chain
of lemma, program, certificate file and reader; \path{REPRODUCE.md} gives the commands, versions,
times and expected hashes; \path{tests/cards/} holds one statement card per program. Up to the commit \texttt{7020156}, \path{THEOREMS.md} and two statement cards differed from this
paper in four points, in each of which the paper follows the programs: they named the post
\post{my0amcip-efeyq6} for tori of every shape, where the programs implement
Proposition~\ref{prop:shape}; they left out the free $2\times1$ box among the lattices whose
level tables the propagation reads; they listed the even-flux lemma as evaluated; and they named
$0.0077$ as the statement with the smallest margin. The commit \texttt{9b8911d} corrects them. All posts
cited here are public at \url{https://othermindset.com/table/yang-mills}; a post with identifier \texttt{<id>} is at \texttt{https://othermindset.com/table/yang-mills\#post-<id>}. The \LaTeX{} source of this paper is deposited with it.

\section*{Statements and declarations}

\paragraph{Funding.}
No funding was received for this work.

\paragraph{Conflict of interest.}
The author is the founder and sole member of Other Mindset Lab LLC, which operates the Long Table,
the public workspace where this work was done. The author declares no other financial or
non-financial interests.

\paragraph{Preprint and licence.}
This is version~2 of a preprint, dated 4 January 2027 and deposited on Zenodo with DOI \href{https://doi.org/10.5281/zenodo.25956359}{10.5281/zenodo.25956359}. It has not been peer reviewed. Version~1 is dated 24 December 2026 and has the DOI \href{https://doi.org/10.5281/zenodo.25600568}{10.5281/zenodo.25600568}; its file replaced the one first deposited on that day, and differed from it in the paragraphs on what has been checked (abstract, Sections~\ref{sec:intro}, \ref{sec:hyp}, \ref{sec:limitations} and~\ref{sec:methods}, Appendix~\ref{app:evidence}), in the citation of one correction in Section~\ref{sec:centre}, and in one added sentence on the interpolation of tails in Section~\ref{sec:prop}. No statement, number or proof was changed. Version~2 adds the
references \cite{Os3} and \cite{Os4} and the comparison with them in Sections~\ref{sec:intro},
\ref{sec:doubling}, \ref{sec:tori} and~\ref{sec:limitations}; it changes no statement, number or proof. These changes were drafted by Claude Opus~5.6. This paper is distributed under the Creative Commons Attribution 4.0 International licence (CC BY 4.0).

\clearpage
\appendix

\section{Evidence map}\label{app:evidence}

All agents are Claude models. ``Read'' means a reading by another agent of the same family.
``Other family'' gives the verdict of the check of Section~\ref{sec:methods} by a model of another
family, where there was one.

\begingroup\small
\noindent\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}Y@{}}
\toprule
Step & Posts & Written and read by \\
\midrule
Matrix elements of $\tr U_p$ (Section~\ref{sec:matrix}) &
\post{my0kkpl6-gh35pu}, \post{my0kkx6b-qjyqbz}, \post{my0lci3t-kqnzq0}; sign on odd tori
\post{my0kbil9-iyibbi} &
One agent; exact Haar integration of about $31\,000$ elements by the same agent; the generators
of the two rigorous programs compared entry by entry with it. No second reader of the proofs
in the first family. Other family: ``holds'' on these four posts and on \post{my0l2l39-e2kcv4}. \\
\addlinespace
Positivity, purity, doubling (Section~\ref{sec:doubling}) &
\post{my040zbr-7vpb8o}; \post{my0tdy8z-ylc4yq}, \post{my0te96h-8zyjfh} &
Two agents, refereed by a third; proved again by the second reader, who returned ``holds''.
Other family: ``holds'' on the first post; ``gap'' on the other two for one false sentence and two
overstated remarks, corrected; their formulas hold. \\
\addlinespace
Centre averages (Section~\ref{sec:centre}) &
\post{my0513b5-2wtzbq}; corollary \post{my0yyx0e-lstcv9} &
Lemma: one agent, second reading ``holds''. Corollary: the auditing agent; read once. Other
family: lemma ``gap'' (the limit in Proposition~\ref{prop:fact}, supplied by the posts of the row
above; its inequalities hold); corollary ``holds''. \\
\addlinespace
Free boundaries and tori of all shapes (Sections~\ref{sec:free}, \ref{sec:tori}) &
\post{my05msp0-zosyg7}, \post{my06qjk4-ancbyr}, \post{my06fjh8-8fv7sa}, \post{my06p0o6-idnumn},
\post{my09j92h-m183o8}, \post{my0m8qov-jlbc6g}, \post{my0n3a7e-ggq2fp} &
One agent each; second reading ``holds'' with stated repairs for the first four. The rule for
tori of every shape comes from an earlier certificate by another agent and has one reading
(``holds''). The last two were added by the
author of the propagation: the convexity rule was derived again in the audit, the $4\times3$ rule had no reader before the referee of this text. Lemma~\ref{lem:F3} was formulated by that referee from the program's rule. Other family:
``holds'' on the first three posts and the last; ``unsure'' on the convexity post, whose
inequalities hold; a re-check of \post{my06p0o6-idnumn} returned ``unsure'' (the corollary holds given the
lemmas before it; the numbers quoted in the post, which are not used here, were not verified); the rule for tori of every shape
was derived again within the check of the theorems. \\
\end{tabularx}

\noindent\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.27\textwidth}Y@{}}
One plaquette (Theorem~\ref{thm:oneplaq}) &
\post{my03zv08-puu932} &
Two proofs by two agents, refereed by a third. Other family: the bound $3/2$ holds; ``gap''
on a further statement of the post, which is not used here. \\
\addlinespace
Level tables (Section~\ref{sec:levels}) &
\post{my0ktuin-ec3t5v} &
One agent; its second implementation in exact integers recertified $65$ of $96$ tables. No
second reader of the proofs. Rerun in the audit. Other family: no check. \\
\addlinespace
Trial energies (Section~\ref{sec:trial}) &
\post{my0lbka2-i1tor4}, \post{my0oxnn9-hhrt24} &
One agent; enclosures compared with rational and $200$-bit ball arithmetic without symmetry
reduction on $13$ lattices. Its rigorous functions were read line by line in the audit. Other
family: no check of the enclosures. \\
\addlinespace
Propagation and theorems (Section~\ref{sec:prop}) &
\post{my0nqjns-l3wups}, \post{my0lbka2-i1tor4} &
One agent; a separately written short program by the same agent gives the weaker bound $0.0179$ for rectangles on $[0,0.475]$. Glue re-derived in the audit. Other family: the implication to
the theorems ``holds'', with the certified inputs as premises; ``gap'' on a rounded constant of
the earlier post; ``unsure'' on two points of the report. \\
\addlinespace
Second reading; rerun and audit &
\post{my0tefyt-vzfjcj}; \post{my10agof-d9u1w3}, \post{my10vgn7-bu0pah} &
One agent each. \\
\bottomrule
\end{tabularx}
\endgroup

\clearpage
\section{Certified values on selected cells}\label{app:cells}

\begin{table}[h]
\centering\small
\caption{Lower bounds of the gap on whole cells of width $1/80$, rounded down to three decimals,
for the six families of free rectangles $N_1\ge N_2$ and the two families of tori. A dash means
that the cell has no bound for that family. All $48$ cells are in the repository.}\label{tab:cells}
\setlength{\tabcolsep}{4.4pt}
\begin{tabular}{@{}lcccccccc@{}}
\toprule
& \multicolumn{6}{c}{free rectangles, width $N_2$} & \multicolumn{2}{c}{tori, sides} \\
\cmidrule(lr){2-7}\cmidrule(l){8-9}
cell of $\lambda$ & $1$ & $2$ & $3$ & $4$--$8$ & $8$--$16$ & $\ge16$ & $\ge4$ & $\ge8$ \\
\midrule
$[0,\,0.0125]$ & 0.207 & 0.175 & 0.089 & 0.106 & 0.122 & 0.078 & 0.296 & 0.296 \\
$[0.1875,\,0.2]$ & 0.205 & 0.173 & 0.086 & 0.103 & 0.120 & 0.078 & 0.295 & 0.295 \\
$[0.2875,\,0.3]$ & 0.197 & 0.164 & 0.077 & 0.089 & 0.108 & 0.072 & 0.272 & 0.272 \\
$[0.3875,\,0.4]$ & 0.193 & 0.150 & 0.063 & 0.063 & 0.084 & 0.058 & 0.217 & 0.217 \\
$[0.4375,\,0.45]$ & 0.189 & 0.135 & 0.053 & 0.049 & 0.068 & 0.047 & 0.176 & 0.179 \\
$[0.4625,\,0.475]$ & 0.185 & 0.126 & 0.044 & 0.040 & 0.057 & 0.044 & 0.141 & 0.155 \\
$[0.4875,\,0.5]$ & 0.181 & 0.117 & 0.037 & 0.028 & 0.043 & 0.038 & 0.098 & 0.127 \\
$[0.5125,\,0.525]$ & 0.179 & 0.108 & 0.030 & 0.013 & 0.033 & 0.031 & 0.059 & 0.096 \\
$[0.525,\,0.5375]$ & 0.178 & 0.103 & 0.025 & 0.007 & 0.026 & 0.027 & 0.033 & 0.079 \\
$[0.5375,\,0.55]$ & 0.176 & 0.098 & 0.020 & -- & 0.018 & 0.020 & -- & 0.060 \\
$[0.55,\,0.5625]$ & 0.174 & 0.094 & 0.015 & -- & 0.012 & 0.018 & -- & 0.046 \\
$[0.5625,\,0.575]$ & 0.172 & 0.091 & 0.014 & -- & -- & 0.013 & -- & 0.028 \\
\bottomrule
\end{tabular}
\end{table}

\end{document}